\pdfoutput=1
\documentclass[11pt,a4paper]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{array}
\usepackage{enumitem}
\usepackage[expansion=false]{microtype}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,shapes.geometric}
\usepackage{hyperref}

\definecolor{ink}{HTML}{142D43}
\definecolor{sea}{HTML}{006B64}
\definecolor{sand}{HTML}{FFF5EC}
\definecolor{lightsea}{HTML}{EEF6F5}
\definecolor{bordersea}{HTML}{9BBDBB}
\definecolor{rust}{HTML}{9E3B19}

\hypersetup{
  colorlinks=true,
  linkcolor=sea,
  citecolor=sea,
  urlcolor=ink,
  pdftitle={Match3 with Public Positions in Two Attention Layers \textemdash\space Exact Counts over Finite Abelian Groups},
  pdfauthor={George Vengrovski}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\qop}{\operatorname{q}}
\newcommand{\RePart}{\operatorname{Re}}
\newcommand{\ImPart}{\operatorname{Im}}
\newcommand{\ii}{\mathrm{i}}
\newcommand{\ee}{\mathrm{e}}
\newcommand{\Lean}[1]{\textup{\texttt{\small #1}}}

\numberwithin{equation}{section}

\title[Match3 with Public Positions]{Match3 with Public Positions in Two Attention Layers\\
  \normalsize Exact Counts over Finite Abelian Groups}

\author{George Vengrovski}
\date{December 2026}

\begin{document}

\begin{abstract}
Given $N$ residues modulo $M$, Match3 asks at each row $i$ whether $x_i+x_j+x_\ell=0$ for some indices $j,\ell$, allowing reuse. Suppose each row receives its index and its residue. For every fixed integer $C\ge 2$ and every $N<M\le CN$, two layers of softmax attention compute the exact number of ordered witness pairs at every row with $mpHD=O(C^2\log^3 N)$. Here $m$ is width, $p$ is bits per scalar, $H$ is the number of heads and $D$ is depth. A single layer of exact softmax needs $mpH=\Omega(N)$ even for the Boolean output when each coordinate is quantized by a nondecreasing map to at most $2^p$ values before head mixing.

The first layer assigns frequencies to existing rows and estimates character sums using a shared family of real exponential scores. The second layer recovers the counts. No extra tokens are needed. For a finite abelian group of order $M$, the same method counts order-$k$ matches at cost $O(\lceil M/N\rceil^2 k^3\log^3(M+N))$. It handles ordered tuples with reuse and unordered subsets of distinct indices excluding the target.

The upper bound holds for two explicit rounding rules with arbitrary shared local maps on finite states. In these models it rules out a polynomial lower bound uniform in $M>N$ under a public-position reading of Conjecture~19 of Sanford, Hsu and Telgarsky. Our result leaves the scalar-only formulation and the case $M=N^4$ unresolved. Lean~4 verifies the main bounds for the stated models.

\end{abstract}

\maketitle

\setcounter{tocdepth}{1}
\tableofcontents
\clearpage

\section{Introduction}
\label{sec:intro}

Sanford, Hsu and Telgarsky~\cite{SHT2023} ask how many resources a transformer needs to recognize a zero-sum triple at each row of a sequence. Given $N$ residues $x_0,\dots,x_{N-1}\in\Z/M\Z$, the $\mathrm{Match3}$ output is
\begin{equation}
\label{eq:match3-def}
  y_i \;=\; \ind\!\left\{\exists\, j,k \in \{0,\dots,N-1\} \text{ such that } x_i + x_j + x_k = 0 \pmod M\right\}.
\end{equation}
Their Theorem~7 gives $mpH=\Omega(N/\log\log N)$ for $M\ge N+1$~\cite{SHT2023}. Our linear bound in Theorem~\ref{thm:one-layer-exact} specifies where the layer quantizes each output. Here $m$ bounds the width, $p$ is the bit budget per scalar and $H$ is the number of heads. To compare depths $D$ we use the product $W=mpHD$.
Their Theorem~20 gives a multilayer construction with $mD=O(N^2)$ in the polynomial-modulus regime. Conjecture~19 in Appendix~C.5 asks whether a polynomial obstruction persists for all $M\ge N+1$. The input convention matters. We give each row the pair $(i,x_i)$. Section~\ref{sec:conj19-scope} compares this choice to the scalar input in the displayed conjecture.

The main separation holds for every $N<M\le CN$ once $C\ge2$ is fixed and $N$ is sufficiently large. A lower bound for one attention layer is compatible with an efficient two-layer construction because a row can play a different role in each layer.

\subsection{Rows as temporary frequency slots}
Enumerating pairs separately for every target would examine $N^3$ triples.
Character orthogonality on a finite abelian group $G$ of order $M$ gives the following two-layer computation for order $k=d+1$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \textbf{First layer.} Each row $\ell \in \{0,\dots,N-1\}$ uses its public index $\ell$ to claim $C = \lceil M/N \rceil$ frequency slots $r = \ell + cN$ ($0 \le c < C$), and uses attention to estimate the character power sums $P_t(r) = \sum_{j=0}^{N-1} \chi_r(x_j)^t$ for $1\le t\le d$ and $r<M$.
  \item \textbf{Local arithmetic.} Each frequency row combines its power sums locally by forming $P_1(r)^d$ (for ordered reuse tuples) or running Newton's identities to obtain the elementary symmetric polynomials $e_0(r),\dots,e_d(r)$ (for unordered distinct-index subsets).
  \item \textbf{Second layer.} Each target row $i$ queries the recovered $x_i$ against all frequency slots, obtaining an estimate $Y_i$ within $1/2$ of the count $c_i$. Rounding its real part recovers $c_i$ exactly.
\end{enumerate}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  box/.style={rectangle, rounded corners=3pt, draw=sea, thick, fill=lightsea,
    minimum width=3.5cm, minimum height=1.25cm, align=center, font=\small},
  arrow/.style={-{Stealth[length=2.4mm]}, thick, ink},
  note/.style={font=\footnotesize, text=ink!80}
]
  \node[box] (l1) {\textbf{Layer 1}\\Measure moments\\and copy $(i,x_i)$};
  \node[box, right=1.15cm of l1] (mid) {\textbf{Shared local map}\\Decode $\hat P_t(r)$ and\\form values $V_h(r)$};
  \node[box, right=1.15cm of mid] (l2) {\textbf{Layer 2}\\Return moments\\at target $x_i$};
  \draw[arrow] (l1) -- (mid);
  \draw[arrow] (mid) -- (l2);
  \node[note, below=0.26cm of l1] {Slots $r=i+cN$};
  \node[note, below=0.26cm of mid] {Powers or Newton identities};
  \node[note, below=0.26cm of l2] {Read out $\lfloor\RePart Y_i+1/2\rfloor$};
\end{tikzpicture}
\caption{Each row holds frequency slots on the first pass and acts as a target on the second. The shared map prepares the values for the return pass using only the first layer's output at that row.}
\label{fig:pipeline}
\end{figure}

Four steps implement these operations with real dot-product softmax attention.
\begin{itemize}[leftmargin=1.8em]
  \item Represent every character $\chi_r(x)$ of an arbitrary finite abelian group $G$ through a short bounded integer dot product (Section~\ref{sec:charts}).
  \item Approximate all $k$ complex phases $\chi_r(x)^t$ ($1 \le t \le k$) simultaneously from a \emph{single} shared bank of $48L+1$ real exponential kernels $\exp(-h s)$ so head count does not multiply by $k$ twice (Section~\ref{sec:exp-basis}).
  \item Invert softmax normalization without adding padding tokens or residual connections, via a balanced half-split reference set and a quadratic position-copy head (Section~\ref{sec:softmax}).
  \item Track all rounding errors end to end under both boundary output rounding and internal fixed-grid rounding (Section~\ref{sec:two-layer}).
\end{itemize}

\subsection{Exact statement of the counting problem}
Let $G$ be a finite abelian group of order $M\ge1$, written additively. Take a sequence of length $N\ge2$ and a matching order $k\ge1$. Put $d = k - 1 \ge 0$. Given $x = (x_0,\dots,x_{N-1}) \in G^N$ and a target index $i \in \{0,\dots,N-1\}$, we consider two counting conventions for witnesses to $x_i + x_{j_1} + \dots + x_{j_d} = 0$.

\begin{definition}[Reuse and distinct witness counts]
\label{def:counts}
Fix $x \in G^N$, $d \ge 0$, and $i \in \{0,\dots,N-1\}$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item The \emph{reuse count} (\Lean{SharedRepeat.tuples}) is the number of ordered $d$-tuples
  \[
    A_i(x,d) \;\coloneqq\; \bigl|\bigl\{(j_1,\dots,j_d) \in \{0,\dots,N-1\}^d : x_i + x_{j_1} + \dots + x_{j_d} = 0\bigr\}\bigr| \;\in\; [0, N^d].
  \]
  Indices may repeat and may coincide with $i$.
  \item The \emph{distinct count} (\Lean{DistinctIdentity.count}) is the number of unordered $d$-element index subsets excluding $i$, given by
  \[
    D_i(x,d) \;\coloneqq\; \bigl|\bigl\{S \subseteq \{0,\dots,N-1\} \setminus \{i\} : |S| = d \text{ and } x_i + \sum_{j \in S} x_j = 0\bigr\}\bigr| \;\in\; \left[0, \binom{N-1}{d}\right].
  \]
  Distinct positions carrying the same group element remain separately eligible. When $d \ge N$ (equivalently $k > N$), $D_i(x,d) = 0$. When $d = 0$ ($k=1$), $A_i = D_i = \ind[x_i = 0]$.
\end{enumerate}
The corresponding Boolean decision at row $i$ is $\ind[A_i > 0]$ or $\ind[D_i > 0]$.
\end{definition}

\begin{example}[Why index deletion differs from value deletion]
\label{ex:z5-dup}
In $G = \Z/5\Z$ with $k = 3$ ($d = 2$), take $x = (1,1,2,2,3)$ (zero-based indices $0,\dots,4$) and target $i = 0$ ($x_0 = 1$, requiring pair sum $4 \bmod 5$).
\begin{itemize}[leftmargin=1.8em]
  \item Under \textbf{reuse}, the ordered witness pairs are $(0,4),(1,4),(4,0),(4,1)$ together with all four pairs in $\{2,3\}^2$, giving $A_0 = 8$.
  \item Under \textbf{distinct indices}, the eligible unordered pairs excluding index $0$ are $\{1,4\}$ and $\{2,3\}$, giving $D_0 = 2$.
  \item Deleting \emph{both} copies of $1$ loses the valid pair $\{1,4\}$ and leaves only $\{2,3\}$.
\end{itemize}
The distinct counts across the five rows are $(2,2,2,2,1)$.
\end{example}

\subsection{Summary of main results}
Table~\ref{tab:summary} pairs the results with their Lean declarations.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.1cm}>{\raggedright\arraybackslash}p{6.5cm}>{\raggedright\arraybackslash}p{4.8cm}@{}}
\toprule
\textbf{Result} & \textbf{Statement and scope} & \textbf{Lean declaration} \\
\midrule
Theorem~\ref{thm:main-upper} (General abelian upper bound) &
  Any finite abelian group $G$ ($|G|=M \le CN$, $C \le M$), all $k \ge 1$, public positions. Both counts and both modes use $D=2$, $m \le 300CL$, $H=2C(48L+1)+1$, $p=768L$, $W \le 5\times 10^7 C^2 L^3$. &
  \Lean{FiniteGroups.abelian}, \Lean{FiniteGroups.two\_layers}, \Lean{FiniteGroups.Good} \\
Corollary~\ref{cor:conj19} (Linear-modulus $\mathrm{Match3}$) &
  For $N < M \le CN$ ($3 \le N$, $C \le N$), $W \le 1.08\times 10^{10} C^2 \ell_N^3$. For fixed $C \ge 2, \delta > 0$, eventually $W < N^\delta$ uniformly over all $M \in (N,CN]$. &
  \Lean{LinearModuli.linear\_range}, \Lean{LinearModuli.subpower}, \Lean{Certificate.subpower} \\
Theorem~\ref{thm:one-layer-exact} (One layer, exact softmax) &
  For cyclic $M>N$ with monotone $2^p$-level quantization before mixing, $N\le4096(k-1)Hmp$ ($k\ge3$, $N\ge8(k-1)k$, both policies). For reuse triples, $N\le1024Hmp$ ($N\ge8$). &
  \Lean{IntervalLower.linear}, \Lean{ExactMatch3.linear}, \Lean{GT.lower} \\
Theorem~\ref{thm:one-layer-grid} (One layer, fixed grid) &
  At $M=2N$, $N\ge 3$, with absolute mass and term ticks $\le 2^p$, $\lfloor(N-1)/2\rfloor \le 2H(m+1)(p+\lceil\log_2 N\rceil+2)$. &
  \Lean{OneLayer.lower} \\
Corollaries~\ref{cor:gap-exact} \&~\ref{cor:gap-grid} (Depth separations) &
  Uniform 2-vs-1 gap over $N<M\le 2N$, $3\le k\le \lceil\log_2(2N)\rceil$ ($O(\log^6 N)$ vs.\ $\Omega(N/\log N)$). Explicit fixed-grid gap at $M=2N$ for all $N\ge 2^{48}$. &
  \Lean{AnchoredGap.separation}, \Lean{BothGap.separation}, \Lean{Separation.one\_layer\_fails} \\
Theorem~\ref{thm:spectral-transfer} \& Prop.~\ref{prop:kernel-rank} &
  Fourier error $\le 2R^{-24}+NVR^{-10}$ and transfer error $\le R^{-5}+\delta$. Kernel error $<1/M$ requires rank $\ge M$. &
  \Lean{FourierLayer.matrix}, \Lean{Spectral.transfer}, \Lean{KernelRank.lower} \\
\bottomrule
\end{tabular}
\caption{Summary of verified theorems and corresponding Lean~4.24.0 declarations in \texttt{georgevenven/Match3-Research}.}
\label{tab:summary}
\end{table}

\subsection{Scope of Conjecture~19}
\label{sec:conj19-scope}
In~\cite[Section~2.1, p.~6]{SHT2023}, the authors allow positional information as part of each token. Their multilayer upper bound~\cite[Theorem~20, p.~24]{SHT2023} uses index-dependent routing. The displayed conjecture~\cite[Appendix~C.5, p.~23]{SHT2023} uses the class $\mathcal{T}_{1,m,1,p}^{D,H}$ with scalar inputs $x_i\in[M]$. Our input has an additional position coordinate.

\textbf{Public positions.} Given $(i,x_i)$, Corollary~\ref{cor:conj19} gives $W=N^{o(1)}$ for $N<M\le CN$ with fixed $C\ge2$. The case $M=2N$ alone excludes any bound $W\ge N^\delta$ with fixed $\delta>0$ uniform over $M>N$, assuming unrestricted shared local maps and either rounding rule of Section~\ref{sec:model}.

\textbf{Scalar inputs.} A shared map of $x_i$ alone gives equal symbols the same state. Our frequency assignment uses $i$ to distinguish them. The scalar case remains open here.

\textbf{Large alphabets.} At $M=N^4$ the construction uses $N^3$ slots per row and gives no subpolynomial bound. We make no claim about learnability.

\subsection{Related work}
Sanford, Hsu and Telgarsky~\cite[Remark~1, pp.~21--22]{SHT2023} separate one and two layers for a distinguished output on their disjointness inputs. Our upper bound counts witnesses at every row on the full domain for linear moduli.

Bounded-range integer 3SUM admits a classical convolution algorithm~\cite[p.~2]{ChanLewenstein}. If $f(a)$ is the frequency of $a$, we compute $A_i(x,2)=(f*f)(-x_i)$ by cyclic convolution with finite-precision softmax heads.

Kozachinskiy et al.~\cite[Theorem~3.6]{Kozachinskiy} study one layer at infinite precision for $M=2N-2$, charging for the readout. Our decoder may act arbitrarily on quantized coordinates. Chen, Peng and Wu~\cite[Appendix~B]{CPW} simulate circuits of symmetric gates with position-dependent encoder transformers.
\section{Computational Model and Rounding Semantics}
\label{sec:model}

A sequence of length $N \ge 2$ consists of $N$ rows indexed by $i \in \{0,\dots,N-1\}$.
Row $i$ starts with its public index $i$ and an encoding of its group element $x_i \in G$ (via a fixed bijection $\mathrm{code}: G \xrightarrow{\sim} \Z/M\Z$).
Between attention layers, every row applies a shared local map to its own state vector. Following the local computation convention in~\cite[Section~2.1]{SHT2023}, the maps are arbitrary functions of the row's finite-precision state and may depend on $(N, G, k)$ and the witness convention, but are fixed before seeing the input $x$.
No auxiliary rows or padding tokens are appended, and no skip connections bypass attention. All inter-row communication passes through bidirectional dot-product softmax attention.

\subsection{Two rounding conventions for attention heads}
Fix an integer precision parameter $L \ge 2$, and set
\begin{equation}
\label{eq:grid-scale}
  R \;\coloneqq\; 2^L, \qquad S \;\coloneqq\; R^{192} = 2^{192L}, \qquad
  \qop(u) \;\coloneqq\; \frac{\lfloor S u \rfloor}{S} \quad (u \in \R).
\end{equation}
For complex numbers $z = a + \ii b \in \C$, the coordinatewise rule is $\qop(z) \coloneqq \qop(a) + \ii \qop(b)$.

In an attention layer with $H$ heads, each head $h$ has query, key, and value matrices $Q_h, K_h, V_h$.
Given input row states $X_0,\dots,X_{N-1}$, the real logit from query row $i$ to source row $j$ is $s_{ij} = \langle Q_h X_i, K_h X_j \rangle$, and each scalar value channel has source entries $v_j = (V_h X_j)_o \in \R$.
Zero padding embeds the feature, inner and output spaces into a common width $m$. The extra coordinates are zero in the inputs and the projection matrices, so they contribute zero to all dot products and values. Heads write to disjoint output coordinates, so summing their outputs preserves the individual values for the next shared map (\Lean{SharedMatrix.layer}).
Each complex channel uses two real coordinates. Logits are real and are nonpositive in our construction. The attention weights are nonnegative.

\begin{definition}[Boundary rounding and internal fixed-grid rounding]
\label{def:rounding-modes}
For $s,v\in\R^N$, we use two rounding rules (\Lean{FourierLayer.Mode}).
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textbf{Boundary rounding} (\Lean{RealHead.head}, \Lean{FourierLayer.Mode.boundary}) applies one floor after exact normalization.
  \[
    \mathrm{Head}_{\mathrm{boundary}}(s, v) \;\coloneqq\;
    \qop\!\left(\frac{\sum_{j=0}^{N-1} \ee^{s_j} v_j}{\sum_{j=0}^{N-1} \ee^{s_j}}\right).
  \]
  \item \textbf{Internal fixed-grid rounding} (\Lean{FullHead.head}, \Lean{FourierLayer.Mode.fixed}) floors each unshifted exponential, normalized probability and weighted term on $S^{-1}\Z$.
  \[
    e_j \;\coloneqq\; \qop(\ee^{s_j}), \qquad Z \;\coloneqq\; \sum_{j=0}^{N-1} e_j, \qquad
    \mathrm{Head}_{\mathrm{fixed}}(s, v) \;\coloneqq\; \sum_{j=0}^{N-1} \qop\!\left(\qop\!\left(\frac{e_j}{Z}\right) v_j\right),
  \]
  with the convention $0/0=0$. All constructed heads have $Z\ge1$.
\end{enumerate}
\end{definition}

Note that the two semantics are genuinely distinct in general (for instance, with three zero scores and values $v_j = 1$, boundary rounding returns $1$ whereas internal fixed-grid rounding returns $3\lfloor S/3\rfloor/S < 1$ for every power-of-two scale $S$). The same matrices work under both rules. In the fixed-grid rule, shifting all logits can change the floors. In our construction each head has maximum logit zero. A reference row attains it in a moment head, and the diagonal attains it in a copy head. Subtracting the maximum therefore has no effect on these heads.

\subsection{Resource accounting}
Following~\cite[Section~2.1]{SHT2023}, we track the resource product $W = mpHD$ using these conventions.
\begin{itemize}[leftmargin=1.8em]
  \item $m$ is the maximum over the input feature width, inner query/key width, head count, and total output width across layers (\Lean{SharedWidth.width}).
  \item $H$ is the number of heads per layer (\Lean{WireCount.Head}).
  \item $p = 768L$ is the conservative signed word size.
  \item $D = 2$ is the number of attention layers.
\end{itemize}
In boundary mode, Lean certifies a single finite real output alphabet $\mathcal{A}$ with $|\mathcal{A}| \le 2^{384L+2}$ containing every head output across all inputs and both layers (\Lean{SharedCertificate.alphabet}).
In fixed-grid mode, Lean certifies that every individual exponential mass $S e_j$, every weighted summand tick $S\qop(\qop(e_j/Z)v_j)$, and every head output numerator $S \cdot \mathrm{Head}_{\mathrm{fixed}}$ is an integer bounded in magnitude by $2^{384L}$ (\Lean{SharedCertificate.Within}).
The product $W$ leaves local circuit size, runtime, table construction and transcendental arithmetic hardware uncharged. A local map need only be specified on reachable states and can be extended by zero elsewhere. Section~\ref{sec:registers} accounts for the fixed-point operations used by the local maps.

\section{Character Orthogonality, Newton Identities, and Target Exclusion}
\label{sec:algebra}

Let $\widehat{G} = \operatorname{Hom}(G, \C^\times)$ be the character group of the finite abelian group $G$ of order $M$.
Every character $\chi \in \widehat{G}$ satisfies $|\chi(x)| = 1$, $\chi(0)=1$, and $\chi(x+y)=\chi(x)\chi(y)$. Decompose $G$ as a product of cyclic groups. The image of a generator of a factor of order $m$ can be any $m$th root of unity, independently across factors. Thus $|\widehat{G}|=M$ and the characters separate points.
Enumerate $\widehat{G} = \{\chi_0,\dots,\chi_{M-1}\}$.
For any $y \in G$, standard character orthogonality states
\begin{equation}
\label{eq:orthogonality}
  \frac{1}{M} \sum_{r=0}^{M-1} \chi_r(y) \;=\; \ind[y = 0].
\end{equation}
Indeed, if $y=0$ every summand equals $1$. If $y\neq 0$, there exists $\psi \in \widehat{G}$ with $\psi(y) \neq 1$, and permuting the characters by $\chi_r\mapsto\psi\chi_r$ multiplies the sum by $\psi(y)$, forcing it to vanish.

\subsection{Ordered tuples with reuse}
For each character index $r \in \{0,\dots,M-1\}$, define the first power sum
\[
  F_r \;\coloneqq\; P_1(r) \;=\; \sum_{j=0}^{N-1} \chi_r(x_j).
\]
Expanding $F_r^d$ over all ordered $d$-tuples $(j_1,\dots,j_d) \in \{0,\dots,N-1\}^d$ and multiplying by $\chi_r(x_i)$ gives the identity (\Lean{SharedRepeat.tuple\_identity}) by~\eqref{eq:orthogonality}
\begin{equation}
\label{eq:reuse-identity}
  \frac{1}{M} \sum_{r=0}^{M-1} \chi_r(x_i) F_r^d
  \;=\; \sum_{j_1,\dots,j_d = 0}^{N-1} \frac{1}{M}\sum_{r=0}^{M-1} \chi_r\!\left(x_i + \sum_{a=1}^d x_{j_a}\right)
  \;=\; A_i(x,d).
\end{equation}

\subsection{Unordered distinct subsets excluding the target}
To forbid index reuse and exclude the target position $i$ without discarding equal symbols at other positions, fix a character index $r$ and set $z_j \coloneqq \chi_r(x_j)$ for $j \in \{0,\dots,N-1\}$.
Introduce a formal indeterminate $u$ and define the elementary symmetric polynomials $e_a = e_a(r)$ ($a \ge 0$) by
\begin{equation}
\label{eq:elem-gen}
  \prod_{j=0}^{N-1} (1 + u z_j) \;=\; \sum_{a=0}^{N} e_a u^a,
  \qquad e_a \coloneqq 0 \quad (a > N).
\end{equation}
Each factor $(1 + u z_j)$ contributes at most once, so $e_a = \sum_{|S|=a} \prod_{j\in S} z_j$, where duplicate symbols at distinct indices retain distinct factors.
Similarly, for any $i \in \{0,\dots,N-1\}$, let $e_b^{(-i)}$ denote the degree-$b$ coefficient of $\prod_{j \neq i}(1 + u z_j)$.

\begin{lemma}[Newton identities and exclusion, \Lean{Newton.identity}]
\label{lem:newton-exclusion}
For $t \ge 1$, let $P_t(r) \coloneqq \sum_{j=0}^{N-1} z_j^t = \sum_{j=0}^{N-1} \chi_r(x_j)^t$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(Newton's recurrence)} $e_0 = 1$, and for every $a \ge 1$,
  \begin{equation}
  \label{eq:newton}
    e_a \;=\; \frac{1}{a} \sum_{t=1}^{a} (-1)^{t-1} e_{a-t} P_t(r).
  \end{equation}
  \item \textup{(Exact single-index deletion)} For every $i \in \{0,\dots,N-1\}$ and every $d \ge 0$,
  \begin{equation}
  \label{eq:deletion}
    z_i\, e_d^{(-i)} \;=\; \sum_{t=0}^{d} (-1)^t z_i^{t+1} e_{d-t}.
  \end{equation}
  \item \textup{(Spectral distinct-count identity)} For every $i \in \{0,\dots,N-1\}$ and $d \ge 0$,
  \begin{equation}
  \label{eq:distinct-identity}
    D_i(x,d) \;=\; \frac{1}{M} \sum_{r=0}^{M-1} \sum_{t=0}^{d} (-1)^t \chi_r(x_i)^{t+1} e_{d-t}(r).
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Comparing coefficients of $u^b$ in $(1 + u z_j)\prod_{\ell \neq j}(1 + u z_\ell) = \prod_{\ell}(1+u z_\ell)$ gives the deletion identity
\begin{equation}
\label{eq:del-step}
  e_b^{(-j)} \;=\; e_b - z_j e_{b-1}^{(-j)} \qquad (b \ge 1), \qquad e_0^{(-j)} = 1.
\end{equation}
For~\textup{(a)}, double-counting pairs $(S, j)$ with $|S|=a$ and $j \in S$ gives $a e_a = \sum_{j=0}^{N-1} z_j e_{a-1}^{(-j)}$ (\Lean{Elementary.double}).
Iterating~\eqref{eq:del-step} on $e_{a-1}^{(-j)}$ yields $e_{a-1}^{(-j)} = \sum_{t=1}^{a} (-1)^{t-1} z_j^{t-1} e_{a-t}$. Multiplying by $z_j$ and summing over $j$ proves~\eqref{eq:newton}.
For~\textup{(b)}, iterating~\eqref{eq:del-step} at $j=i$ from $b=d$ down to $0$ gives $e_d^{(-i)} = \sum_{t=0}^d (-1)^t z_i^t e_{d-t}$, and multiplying by $z_i$ yields~\eqref{eq:deletion}.
For~\textup{(c)}, averaging~\eqref{eq:deletion} over $r \in \{0,\dots,M-1\}$ and applying~\eqref{eq:orthogonality} to each subset $S \subseteq \{0,\dots,N-1\}\setminus\{i\}$ of size $d$ gives
\[
  \frac{1}{M}\sum_{r=0}^{M-1} z_i e_d^{(-i)}(r)
  \;=\; \sum_{\substack{S \subseteq \{0,\dots,N-1\}\setminus\{i\}\\ |S|=d}} \frac{1}{M}\sum_{r=0}^{M-1} \chi_r\!\left(x_i + \sum_{j\in S} x_j\right)
  \;=\; D_i(x,d),
\]
valid for all $d \ge 0$, including $d=0$ and $d \ge N$ (where $e_d^{(-i)} \equiv 0$).
\end{proof}

Observe that at $k=3$ ($d=2$), $e_2 = \frac12(P_1^2 - P_2)$ and~\eqref{eq:deletion} becomes $z_i e_2 - z_i^2 e_1 + z_i^3$, removing diagonal pairs $(j,j)$ and pairs containing $i$ while preserving distinct copies of $x_i$ at indices $j \neq i$.

\subsection{Packing frequencies across the \texorpdfstring{$N$}{N} rows}
\label{sec:packing}
Given $C \ge 1$ with $M \le CN$ (in particular $C = \lceil M/N\rceil$), row $\ell \in \{0,\dots,N-1\}$ owns the $C$ frequency slots
\[
  r(\ell, c) \;\coloneqq\; \ell + cN \qquad (0 \le c < C).
\]
Every frequency $r \in \{0,\dots,M-1\}$ appears at a unique pair $(\ell, c)$ (\Lean{Packing.sum\_zmod\_packed}). When $\ell+cN\ge M$, the slot can use the address $(\ell+cN)\bmod M$ in Pass~1. Its Pass~2 payload is zero. The row still participates in normalization, which the reference channel accounts for. The final readout divides by $M$.
Table~\ref{tab:packing} illustrates this assignment for $M=8$, $N=5$, $C=2$.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}lccccc@{}}
\toprule
\textbf{Slot} & \textbf{Row 0} & \textbf{Row 1} & \textbf{Row 2} & \textbf{Row 3} & \textbf{Row 4} \\
\midrule
$c = 0$ & $r = 0$ & $r = 1$ & $r = 2$ & $r = 3$ & $r = 4$ \\
$c = 1$ & $r = 5$ & $r = 6$ & $r = 7$ & $0$ (pad) & $0$ (pad) \\
\bottomrule
\end{tabular}
\caption{Frequency-slot packing for $M=8$, $N=5$, $C=2$. Even when two rows hold identical input symbols $x_{\ell_1} = x_{\ell_2}$, their public indices $\ell_1 \neq \ell_2$ assign them disjoint frequencies.}
\label{tab:packing}
\end{table}

\section{Short Integer Character Charts for Finite Abelian Groups}
\label{sec:charts}

Attention logits are real inner products, whereas Section~\ref{sec:algebra} uses complex phases $\chi_r(x)$.
We bridge the two by representing every character exponent as a short nonnegative integer dot product.
We use the precision schedule (\Lean{OrderBudget.base}, \Lean{OrderBudget.bits})
\begin{equation}
\label{eq:schedule}
  B \;\coloneqq\; \max\!\bigl(2,\,\lceil \log_2 \max(M, N+3)\rceil\bigr),
  \qquad L \;\coloneqq\; (d+1)B = kB,
  \qquad R \;\coloneqq\; 2^L.
\end{equation}
Directly from~\eqref{eq:schedule}, $L \ge 2$, $N \le R$, $M \le R$, and $(N+3)^d \le (2^B)^d \le R$ (\Lean{OrderBudget.bounds}).

\begin{definition}[Short character chart, \Lean{CharacterChart.Chart}]
\label{def:chart}
A \emph{short character chart} for $G$ (with $|G|=M$) of base $B$ and denominator $P \ge 1$ consists of a finite feature index set $J$ with $|J| \le 2B$, an enumeration $\chi_0,\dots,\chi_{M-1}$ of $\widehat{G}$, binary element features $a: G \times J \to \{0,1\}$, and integer character features $b: \{0,\dots,M-1\} \times J \to \{0,\dots,P-1\}$ such that for every $r \in \{0,\dots,M-1\}$ and $x \in G$,
\begin{equation}
\label{eq:chart-prop}
  T(r,x) \;\coloneqq\; \sum_{\ell \in J} a_\ell(x)\, b_\ell(r) \;\le\; B P,
  \qquad \chi_r(x) \;=\; \exp\!\left(\frac{2\pi\ii\, T(r,x)}{P}\right).
\end{equation}
\end{definition}

\begin{proposition}[Existence of short character charts]
\label{prop:charts}
Let $G$ be a finite abelian group of order $M \ge 1$, and let $B \ge \max(2,\lceil \log_2 M\rceil)$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textbf{Cyclic groups} ($G = \Z/M\Z$, \Lean{CyclicChart.chart}). Take $J = \{0,\dots,B-1\}$, $P = M$, $a_\ell(x) = \mathrm{bit}_\ell(x) \in \{0,1\}$, and $b_\ell(r) = (2^\ell r) \bmod M \in [0,M)$. Then $T(r,x) \equiv rx \pmod M$ and $T(r,x) \le B(M-1) \le BM$.
  \item \textbf{Bitwise XOR groups} ($G = (\Z/2\Z)^b$, $M=2^b$, \Lean{Walsh.system}). Take $J = \{0,\dots,b-1\}$, $P = 2$, $a_\ell(x) = x_\ell \in \{0,1\}$, and $b_\ell(r) = r_\ell \in \{0,1\}$. Then $\chi_r(x) = (-1)^{T(r,x)}$ and $T(r,x) \le b \le 2B$.
  \item \textbf{Every finite abelian group} (\Lean{ShortBasis.exists\_basis}, \Lean{CharacterChart.abelian}). There exists a subset $E \subseteq G$ with $|E| \le B$ such that every $x \in G$ admits a representation $x = \sum_{e \in E} \sigma_e(x)\, e$ with $\sigma_e(x) \in \{-1,0,1\}$. Setting $J = E \times \{+,-\}$ (so $|J| = 2|E| \le 2B$) and $P = M$ yields a short character chart satisfying~\eqref{eq:chart-prop}.
\end{enumerate}
\end{proposition}

\begin{proof}
Parts~\textup{(a)} and~\textup{(b)} are immediate.
For~\textup{(c)}, let $E \subseteq G$ be a subset of maximal cardinality whose $2^{|E|}$ subset sums $\sum_{e \in S} e$ ($S \subseteq E$) are pairwise distinct.
Because all subset sums lie in $G$, we have $2^{|E|} \le M \le 2^B$, hence $|E| \le B$.
For any $x \in G$, if $x \in E$ then $x = 1\cdot x$. Otherwise $E \cup \{x\}$ contains distinct subsets $S_1,S_2$ with equal sums by maximality.
Since subset sums inside $E$ are distinct, $x$ belongs to exactly one of $S_1, S_2$, say $x \in S_1 \setminus S_2$. Cancelling $S_1 \cap S_2$ expresses $x = \sum_{e \in S_2\setminus S_1} e - \sum_{e \in (S_1\setminus\{x\})\setminus S_2} e$ with coefficients in $\{-1,0,1\}$.
Give each $e \in E$ two binary indicators $a_{e,+}(x) = \ind[\sigma_e(x)=1]$ and $a_{e,-}(x) = \ind[\sigma_e(x)=-1]$. At most one sign is active per $e \in E$, so $\sum_{\ell \in J} a_\ell(x) \le |E| \le B$.
Because $M\cdot e = 0$ in $G$, every $\chi_r(\pm e)$ is an $M$-th root of unity, so there exists a unique integer $b_{e,\pm}(r) \in \{0,\dots,M-1\}$ with $\chi_r(\pm e) = \exp(2\pi\ii\, b_{e,\pm}(r)/M)$ (\Lean{CharacterRoot.represent}).
Summing gives $\chi_r(x) = \exp(2\pi\ii\, T(r,x)/M)$ and $T(r,x) \le |E|(M-1) \le BM$.
\end{proof}

Note that in~\textup{(a)}, reducing each key residue $b_\ell(r) = (2^\ell r) \bmod M$ individually keeps $T(r,x) \le BM$ even when the raw product $rx$ is near $M^2$ (for example, at $M=13$, $x=11=1+2+8$, $r=8$, the keys are $8, 3, 12$ and $T=23 \equiv 88 \equiv 10 \pmod{13}$).
In~\textup{(c)}, the maximal set $E$ and encoding table depend only on $G$ and can be fixed before seeing the input.

\section{Shared Real Exponential Basis and Softmax Normalization}
\label{sec:exp-basis}

\subsection{Approximating all \texorpdfstring{$k$}{k} powers from one real kernel bank}
Given a chart value $0 \le T \le BP$, rescale to
\begin{equation}
\label{eq:scaled-s}
  s \;\coloneqq\; \frac{T}{4 B P} \;\in\; \left[0, \frac{1}{4}\right].
\end{equation}
For any power $t \in \{1,\dots,k\}$, define the purely imaginary frequency $w_t \coloneqq 8\pi\ii\, t B$, so that $\chi_r(x)^t = \exp(2\pi\ii\, t T / P) = \exp(w_t s)$.
Set $K \coloneqq 48L$. We approximate $\exp(w_t s)$ uniformly on $[0, 1/4]$ by a linear combination of the $K+1$ real exponentials $\exp(-h s)$ ($0 \le h \le K$), where \emph{only the linear coefficients depend on $t$}.

\begin{lemma}[Shared exponential phase approximation, \Lean{SharedPhase.grid\_error}]
\label{lem:phase-approx}
Fix $L = kB \ge 2$, $R = 2^L$, $K = 48L$, and $t \in \{1,\dots,k\}$ (see also \Lean{PhaseApprox.approximation} and \Lean{SharedPhase.weights}).
Define $c_0 = 1$ and $c_{a+1} = c_a \frac{w_t + a}{a+1}$ for $a \ge 0$, and put
\begin{equation}
\label{eq:alpha-def}
  \alpha_{t,h} \;\coloneqq\; (-1)^h \sum_{a=h}^{K} \binom{a}{h} c_a \qquad (0 \le h \le K).
\end{equation}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item For every $s \in [0, 1/4]$,
  \begin{equation}
  \label{eq:phase-err}
    \left|\sum_{h=0}^{K} \alpha_{t,h} \ee^{-h s} - \ee^{w_t s}\right|
    \;\le\; 20L \cdot 2^{-16L} \;\le\; R^{-10}.
  \end{equation}
  \item The $\ell_1$ norm of the coefficients satisfies
  \begin{equation}
  \label{eq:alpha-l1}
    \sum_{h=0}^{K} |\alpha_{t,h}| \;\le\; 2 R^{128},
    \qquad \text{and hence} \qquad
    \sum_{h=0}^{K} |\qop(\alpha_{t,h})| \;\le\; R^{130}.
  \end{equation}
  \item Replacing $\alpha_{t,h}$ by its grid-rounded value $\qop(\alpha_{t,h})$ satisfies, for all $s \in [0,1/4]$,
  \begin{equation}
  \label{eq:phase-grid-err}
    \left|\sum_{h=0}^{K} \qop(\alpha_{t,h}) \ee^{-h s} - \ee^{w_t s}\right|
    \;\le\; 2 R^{-10}.
  \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Define $F(s) \coloneqq \sum_{a=0}^K c_a (1 - \ee^{-s})^a$. Expanding $(1 - \ee^{-s})^a = \sum_{h=0}^a \binom{a}{h}(-1)^h \ee^{-h s}$ and exchanging sums gives $F(s) = \sum_{h=0}^K \alpha_{t,h}\ee^{-h s}$ (\Lean{PhaseBounds.poly\_expansion}).
Differentiating $F$ and using $(a+1)c_{a+1} = (w_t + a)c_a$ cancels the terms of degree below $K$ in $F^\prime-w_t F$, giving
\begin{align*}
  F'(s) &= \sum_{a=1}^K a c_a (1 - \ee^{-s})^{a-1} \ee^{-s}
         = \sum_{a=0}^{K-1} (a+1) c_{a+1} (1 - \ee^{-s})^a (1 - (1 - \ee^{-s})) \\
        &= \sum_{a=0}^{K-1} (w_t + a) c_a (1 - \ee^{-s})^a - \sum_{a=0}^{K-1} (w_t + a) c_a (1 - \ee^{-s})^{a+1} \\
        &= w_t F(s) - (K + w_t) c_K (1 - \ee^{-s})^K.
\end{align*}
Consequently,
\[
  \frac{\mathrm{d}}{\mathrm{d}s}\bigl(\ee^{-w_t s} F(s)\bigr)
  \;=\; -\ee^{-w_t s}(K + w_t) c_K (1 - \ee^{-s})^K.
\]
Put $A \coloneqq 32L$. Since $t \le k$ and $8\pi < 32$, we have $|w_t| = 8\pi t B \le 32 k B = A$.
By induction on $a$, $|c_a| \le \binom{A+a}{a} \le 2^{A+a}$.
Since $w_t \in \ii\R$, $|\ee^{-w_t s}| = 1$, and $0 \le 1 - \ee^{-s} \le s \le 1/4$ on $[0, 1/4]$.
Integrating from $0$ (where $\ee^{-w_t\cdot 0}F(0) = 1$) to $s \in [0, 1/4]$ yields
\begin{align*}
  |F(s) - \ee^{w_t s}|
  &= |\ee^{-w_t s}F(s) - 1|
  \;\le\; (K + A)\, 2^{A + K} \int_0^{1/4} u^K \,\mathrm{d}u \\
  &\le\; \frac{K+A}{K+1}\, 2^{A+K}\, 4^{-(K+1)}
  \;\le\; 20L \cdot 2^{-16L} \;\le\; R^{-10},
\end{align*}
using $A=32L$, $K=48L$, $A+K-2K = -16L$, and $20L \le 2^{6L}$ for $L \ge 2$.
For~\textup{(b)}, summing~\eqref{eq:alpha-def} gives
\[
  \sum_{h=0}^{K} |\alpha_{t,h}|
  \;\le\; \sum_{a=0}^{K} |c_a| \sum_{h=0}^{a} \binom{a}{h}
  \;\le\; \sum_{a=0}^{K} 2^{A+2a}
  \;\le\; 2^{A+2K+1} \;=\; 2 \cdot 2^{128L} \;=\; 2 R^{128}.
\]
Each complex grid floor shifts a coefficient by at most $\sqrt{2} S^{-1}$, adding at most $(K+1)\sqrt{2}R^{-192} \le R^{-10}$ to~\eqref{eq:phase-err}, giving~\eqref{eq:phase-grid-err} and the slack upper bound in~\eqref{eq:alpha-l1}.
\end{proof}

\subsection{Recovering unnormalized sums from normalized softmax}
\label{sec:softmax}
Softmax normalizes each row's weights to sum to $1$, whereas the Fourier moments require unnormalized sums $\sum_{j=0}^{N-1} \ee^{-h s_j} v_j$.
We recover the missing denominator using a balanced partition of the existing $N$ rows (\Lean{Balanced.halves}, \Lean{SoftmaxSums.split\_softmax\_recovery}).

Partition $\{0,\dots,N-1\}$ by public position into two disjoint halves $P_0, P_1$ of sizes $\lfloor N/2 \rfloor$ and $\lceil N/2 \rceil$ (since $N \ge 2$, both halves are nonempty and each has size $b \ge N/3$, while the active half has size at most $2b$).
For each slot $c \in \{0,\dots,C-1\}$ and kernel index $h \in \{0,\dots,K\}$, we use two heads. One takes $P_0$ as active and $P_1$ as reference. The other reverses these roles.
Fix one head with active set $A$ and reference set $B_{\mathrm{ref}}$ of size $b$.
\begin{itemize}[leftmargin=1.8em]
  \item Every active source $j \in A$ carries key features yielding logit $s^{\mathrm{impl}}_j = \qop(-h/(4BP))\, T_j \le 0$ and three value channels $(\RePart v_j, \ImPart v_j, 0)$.
  \item Every reference source $j \in B_{\mathrm{ref}}$ has zeroed key features (hence logit $0$ and exponential weight $1$) and value channels $(0, 0, 1)$.
\end{itemize}
In the ideal calculation before either score or output rounding, writing $Z = b + \sum_{j \in A} \ee^{-h s_j}$, the head outputs the complex vector $u = Z^{-1}\sum_{j \in A} \ee^{-h s_j} v_j$ and the scalar reference flag $a = b/Z$.
Because $0 < \ee^{-h s_j} \le 1$ and $|A| \le 2b$, we always have
\[
  \frac{1}{3} \;\le\; \frac{b}{b + |A|} \;\le\; a \;\le\; 1,
  \qquad \text{and} \qquad
  \frac{b\, u}{a} \;=\; \sum_{j \in A} \ee^{-h s_j} v_j.
\]
For each half the actual local map applies $\qop(b\hat u/\hat a)$ to the computed outputs $\hat u,\hat a$, flooring each real coordinate as in \Lean{GenericHead.piece}. Adding the two recovered half-sums gives the full unnormalized moment $U_h \approx \sum_{j=0}^{N-1} \ee^{-h s_j} v_j$, with denominators uniformly bounded away from zero even when all active exponentials are tiny.

\subsection{Copying position and token without residual connections}
To preserve each row's public index $i$ and input code $\mathrm{code}(x_i) \in [0, M-1]$ across Layer~1 without a residual connection, we include one dedicated copy head (\Lean{SharedRows.copy\_eq}).
With query $(-192L i^2,384L i,-192L)$ and key $(1,j,j^2)$, the dot product gives
\[
  s^{\mathrm{copy}}_{ij} \;=\; -192L (i - j)^2 \;\le\; 0,
\]
with value channels $(j, \mathrm{code}(x_j), 0)$. The local decoder rounds the first two outputs to integers by adding $1/2$ and taking the integer floor in boundary mode. In fixed-grid mode the outputs are already integers.
At $j = i$, $s^{\mathrm{copy}}_{ii} = 0$ gives unnormalized weight $1$. For $j \neq i$, $(i-j)^2 \ge 1$ gives $\ee^{s^{\mathrm{copy}}_{ij}} \le \ee^{-192L} < 2^{-192L} = S^{-1}$.
In fixed-grid mode, every off-diagonal exponential floors identically to $0$, so the copy is exact.
In boundary mode, total off-diagonal mass is at most $N\ee^{-192L}$. Multiplying by the maximum payload $R$ and adding one grid tick $S^{-1}$ leaves total error strictly below $1/2$, so rounding to the nearest integer recovers $(i, \mathrm{code}(x_i))$ identically.

\section{Error Propagation, Two-Layer Construction, and Main Upper Bounds}
\label{sec:two-layer}

\subsection{Single-moment and transform precision}
Put $\eta \coloneqq S^{-1} = R^{-192}$.
Fix a chart with $1\le P\le R$ as in Section~\ref{sec:charts}, a query row, valid integer dot products $0 \le T_j \le BP$, $s_j = T_j/(4BP)$, and complex payloads $v_j$ with $|v_j| \le 4R^2$. Assume $N\le R$ and $1\le B\le L$ as in the precision schedule.
Because the implemented score uses $\qop(-h/(4BP))$ (one grid floor) multiplied by the exact integer $T_j \le BP \le R^2$, each logit deviates from $-h s_j$ by at most $R^2 \eta$.
Since $\frac{\mathrm{d}}{\mathrm{d}u}\ee^u \le 1$ on $(-\infty, 0]$, the exponential error (including the grid floor in fixed mode) is at most $R^3 \eta$.
Both the ideal and computed partition sums are at least $b\ge1$. Table~\ref{tab:moment-errors} compares each computed coordinate with its ideal value (\Lean{Coord.bound}, \Lean{RealCoord.coord\_err}, \Lean{SharedBank.sample\_error}).
A mass changes by at most $R^3\eta$ and the partition sum by at most $R^4\eta$. Subtract the two ratios and use the unit upper bound on each mass. Including one probability floor costs at most $(R^3+R^4+1)\eta$ in total. In fixed mode multiplying a probability by a flag in $\{0,1\}$ incurs no further error. In boundary mode there is only the final floor. Thus the flag error is at most $R^6\eta$, so $\hat a\ge 1/3-R^6\eta\ge 1/6$.
For a payload coordinate the error is at most $[R(4R^2 R^5+1)+1]\eta\le R^{10}\eta$. Since $|bu/a|\le 4R^3$, division by the flag and the recovery floor cost at most $[6(R^{11}+4R^9)+1]\eta\le R^{13}\eta$. Combining the two complex half-sums gives $2\sqrt{2} R^{13}\eta\le R^{-170}$.

\begin{table}[htbp]
\centering
\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.9cm}c>{\raggedright\arraybackslash}p{7.5cm}@{}}
\toprule
\textbf{Quantity (per real coordinate)} & \textbf{Error} & \textbf{Justification} \\
\midrule
Partition sum $Z$ & $R^4\eta$ & At most $N \le R$ active terms, each $\le R^3\eta$ \\
Normalized probability $p_j$ & $R^5\eta$ & Quotient difference with $Z \ge 1$ \\
Reference flag $a = b/Z$ & $R^6\eta$ & Sum over $b \le R$ reference rows \\
Weighted output coordinate $u$ & $R^{10}\eta$ & Payload $|v_j| \le 4R^2$ plus product floors \\
Recovered sum $\qop(b\hat u/\hat a)$ & $R^{13}\eta$ & $\hat a\ge 1/6$. Before flooring, the error is at most $6(b|\hat u-u|+|bu/a|\,|\hat a-a|)$. Add $\eta$ for the floor. \\
Combined complex moment $U_h$ & $R^{-170}$ & Two halves and two real coordinates ($R^{13}\eta \ll R^{-170}$) \\
\bottomrule
\end{tabular}
\caption{Conservative error propagation through a single shared-bank moment $U_h$ under both boundary and internal fixed-grid rounding ($\eta = R^{-192}$).}
\label{tab:moment-errors}
\end{table}

\begin{lemma}[Shared-bank transform lemma, \Lean{SharedBank.analyze}]
\label{lem:transform}
Assume $|v_j| \le 1$ for all $j \in \{0,\dots,N-1\}$ and let $U_h$ ($0 \le h \le K$) be the recovered complex moments from Table~\ref{tab:moment-errors} under either rounding mode. Then for every $t \in \{1,\dots,k\}$,
\begin{equation}
\label{eq:transform-lemma}
  \left|\qop\!\left(\sum_{h=0}^{K} \qop(\alpha_{t,h})\, U_h\right) - \sum_{j=0}^{N-1} \exp\!\left(\frac{2\pi\ii\, t T_j}{P}\right) v_j\right|
  \;\le\; R^{-8}.
\end{equation}
\end{lemma}

\begin{proof}
Splitting into the final complex floor ($\le \sqrt{2}R^{-192} \le R^{-190}$), the moment errors summed against~\eqref{eq:alpha-l1} ($\le (K+1) R^{130} R^{-170} \le R^5 R^{-40} = R^{-35}$ since $K+1 = 48L+1 \le R^5$), and the rounded kernel approximation~\eqref{eq:phase-grid-err} summed over $N \le R$ unit payloads ($\le 2N R^{-10}$), we obtain total error at most $R^{-190} + R^{-35} + 2R^{-9} \le R^{-8}$ (since $R = 2^L \ge 4$).
\end{proof}

\subsection{Local power-sum and Newton recurrence stability}
In Layer~1, every source supplies unit payload $v_j = 1$.
For each frequency slot $r = \ell + cN < M$ owned by row $\ell$, the row-local map decodes approximations $\hat{P}_t(r) \coloneqq \qop(\sum_{h=0}^K \qop(\alpha_{t,h}) U_h(r))$ for $1 \le t \le d$, satisfying $|\hat{P}_t(r) - P_t(r)| \le R^{-8}$ by Lemma~\ref{lem:transform} and $|P_t(r)| \le N$.
It then constructs $k = d+1$ local coefficients $\hat{u}_0(r),\dots,\hat{u}_d(r)$ approximating the ideal values
\[
  u_t(r) \;=\;
  \begin{cases}
    P_1(r)^d & \text{if reuse and } t = 0,\\
    0        & \text{if reuse and } 1 \le t \le d,\\
    (-1)^t e_{d-t}(r) & \text{if distinct and } 0 \le t \le d.
  \end{cases}
\]
For reuse, $\hat{P}_1(r)^a$ is computed by repeated multiplication with one complex floor $\qop$ per step (\Lean{SharedRepeat.power\_size}).
For distinct indices, we set $\hat{e}_0(r) = 1$ and, for $1 \le a \le d$,
\[
  \hat{e}_a(r) \;=\; \qop\!\left(\frac{1}{a}\sum_{t=1}^{a} (-1)^{t-1} \hat{e}_{a-t}(r)\hat{P}_t(r)\right)
\]
(\Lean{NewtonError.propagate}).

\begin{lemma}[Stability of local recurrences, \Lean{NewtonError.propagate}]
\label{lem:local-stability}
Under either witness rule (see also \Lean{SharedRepeat.power\_size}), for every degree $0 \le a \le d$ the computed values satisfy
\begin{align*}
  |\hat{e}_a(r)|,\; |\hat{P}_1(r)^a_{\mathrm{comp}}| &\;\le\; (N+3)^a,\\
  |\hat{e}_a(r) - e_a(r)|,\; |\hat{P}_1(r)^a_{\mathrm{comp}} - P_1(r)^a| &\;\le\; (N+3)^a R^{-8}.
\end{align*}
In particular, since $(N+3)^d \le R$, every final coefficient satisfies $|\hat{u}_t(r)| \le R$ and $|\hat{u}_t(r) - u_t(r)| \le R^{-7}$.
\end{lemma}

\begin{proof}
Proceed by induction on $a$, the base $a=0$ being exact ($1 \le 1$, error $0$).
At step $a \ge 1$, put $F \coloneqq (N+3)^{a-1}$. For each term $\hat{f} \hat{P}_t$ where $|\hat{f}| \le F$, $|\hat{f}-f| \le F R^{-8}$, $|P_t| \le N$, and $|\hat{P}_t - P_t| \le R^{-8}$, we have $|\hat{P}_t| \le N + R^{-8} \le N+1$, so $|\hat{f}\hat{P}_t| \le F(N+1)$ and
\[
  |\hat{f}\hat{P}_t - f P_t|
  \;\le\; |\hat{f}-f|\cdot|P_t| + |\hat{f}|\cdot|\hat{P}_t - P_t|
  \;\le\; F(N+1) R^{-8}.
\]
For Newton's recurrence, averaging $a$ such terms divides by $a$, leaving magnitude at most $F(N+1)$ and pre-floor error at most $F(N+1)R^{-8}$.
Adding the complex floor $\le \sqrt{2}R^{-192} \le F R^{-8}$ yields magnitude at most $F(N+2) \le (N+3)^a$ and error at most $F(N+2)R^{-8} \le (N+3)^a R^{-8}$. The identical estimate holds for repeated multiplication by $\hat{P}_1$.
\end{proof}

\subsection{Second-layer value blending and main upper bound}
In Layer~2, target row $i$ wants to approximate
\[
  \frac{1}{M} \sum_{r=0}^{M-1} \sum_{t=0}^{d} \chi_r(x_i)^{t+1} u_t(r).
\]
Crucially, the real exponential kernels $\exp(-h s(r, x_i))$ do not depend on $t$.
Swapping the sums over $t$ and $h$ lets each frequency row fold all $k$ powers into a \emph{single} value channel per kernel index $h \in \{0,\dots,K\}$ (\Lean{Blend.value}). With $D_0 \coloneqq R^{132}$, each frequency slot $r < M$ prepares
\begin{equation}
\label{eq:blend-value}
  V_h(r) \;\coloneqq\; \qop\!\left(\frac{1}{D_0} \sum_{t=0}^{d} \qop(\alpha_{t+1,h})\, \hat{u}_t(r)\right)
  \qquad (0 \le h \le K),
\end{equation}
and padding slots ($r \ge M$) set $V_h = 0$.
By Lemmas~\ref{lem:phase-approx}\textup{(b)} and~\ref{lem:local-stability}, $|\qop(\alpha_{t+1,h})| \le R^{130}$ and $|\hat{u}_t(r)| \le R$, while $k = d+1 \le L \le R$, so before flooring the magnitude is at most $R \cdot R^{130} \cdot R / D_0 = 1$ (\Lean{Blend.value\_bound}).
The final floor adds at most $\sqrt{2}/S$, so $|V_h(r)|\le4R^2$ as required by Table~\ref{tab:moment-errors}.
Both layers use the same matrices. Write $\bar r(i,c)=r(i,c)\bmod M$ to include inactive slots. In Layer~1, row $i$ puts the features $b_\ell(\bar r(i,c))$ in the query block and the bits $a_\ell(x_i)$ in the source block. It sends unit payloads. The shared middle map recovers $i,x_i$ from the copy head and computes~\eqref{eq:blend-value} from that row's moments. For Layer~2 it puts $a_\ell(x_i)$ in the query block and $b_\ell(\bar r(i,c))$ in the source block. In each pass the active dot product before multiplication by the common slope is exactly $T(r,x)$, and no local map reads another row. Row $i$ recovers the $C(K+1)$ moments $U^{(2)}_{c,h}(i)$ for its target $x_i$, forms
\begin{equation}
\label{eq:final-readout}
  Y_i \;\coloneqq\; \qop\!\left(\frac{D_0}{M} \sum_{c=0}^{C-1} \sum_{h=0}^{K} U^{(2)}_{c,h}(i)\right),
\end{equation}
and outputs $\lfloor \RePart Y_i + 1/2 \rfloor$ (exact count) and $\ind[\RePart Y_i > 1/2]$ (Boolean match).

\filbreak
\begin{theorem}[General abelian two-layer upper bound, \Lean{FiniteGroups.abelian}]
\label{thm:main-upper}
Let $G$ be finite abelian of order $M$, with $N\ge2$, $1\le C\le M$ and $M\le CN$. A single short chart for $G$ yields, for each $k=d+1\ge1$, a two-layer softmax network with public positions and no extra rows (\Lean{FiniteGroups.two\_layers}).
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \textbf{Exact recovery.} Under both \Lean{FourierLayer.Mode.boundary} and \Lean{FourierLayer.Mode.fixed}, for every input $x \in G^N$ and every row $i \in \{0,\dots,N-1\}$,
  \[
    |Y_i - c_i| \;<\; \frac{1}{2}, \qquad
    \lfloor \RePart Y_i + 1/2 \rfloor = c_i, \qquad
    \bigl(\RePart Y_i > 1/2 \iff c_i > 0\bigr),
  \]
  where $c_i$ is either $A_i(x,d)$ (reuse) or $D_i(x,d)$ (distinct), selectable by the shared middle local map without changing the attention matrices.
  \item \textbf{Dimensions and cost.} With $L = k\max(2,\lceil\log_2\max(M,N+3)\rceil)$,
  \begin{gather*}
    D = 2,\qquad H = 2C(48L+1)+1,\qquad m \le 300CL,\qquad p = 768L,\\
    W = mpHD \;\le\; 50{,}000{,}000\, C^2 L^3 \;=\; O\!\left(C^2 k^3 \log^3(M+N)\right).
  \end{gather*}
  \item \textbf{Finite precision.} In boundary mode, every head output across all inputs and both layers belongs to a single finite alphabet $\mathcal{A}$ with $|\mathcal{A}| \le 2^{384L+2}$. In fixed-grid mode, the integer ticks of each exponential mass, weighted summand and head output have magnitude at most $2^{384L}$.
\end{enumerate}
\end{theorem}

\begin{proof}
We assemble the error budget for~\eqref{eq:final-readout} (\Lean{Blend.row\_error}, \Lean{SharedCorrect.recover}).
For each active frequency $r$, summing $D_0 V_h(r)\ee^{-h s(r,x_i)}$ over $h \in \{0,\dots,K\}$ approximates the target sum $\sum_{t=0}^d \chi_r(x_i)^{t+1}\hat{u}_t(r)$ to within
\[
  D_0(K+1)\sqrt{2}R^{-192} \;+\; \sum_{t=0}^d |\hat{u}_t(r)|\cdot 2R^{-10}
  \;\le\; R^{132} R^5 R^{-190} + R \cdot (2R^{-10} R) \;\le\; R^{-7},
\]
using~\eqref{eq:phase-grid-err}, $k \le R$, and $|\hat{u}_t(r)| \le R$.
For one slot $c$, the moment errors from Table~\ref{tab:moment-errors} add at most $D_0(K+1)R^{-170} \le R^{-33}$, and summing the per-source approximation error over $N \le R$ sources gives at most $R^{-33} + R\cdot R^{-7} \le R^{-5}$.
Summing over $C \le M$ slots and dividing by $M$ preserves the $R^{-5}$ bound.
Replacing $\hat{u}_t(r)$ by the exact $u_t(r)$ adds at most $k R^{-7} \le R\cdot R^{-7} = R^{-6}$ by Lemma~\ref{lem:local-stability} and $|\chi_r(x_i)| = 1$.
Finally, the outer complex floor adds at most $\sqrt{2}R^{-192} \le R^{-190}$.
Since $R = 2^L \ge 4$,
\[
  |Y_i - c_i| \;\le\; R^{-190} + R^{-5} + R^{-6} \;<\; \frac{1}{2}.
\]
Because $c_i \in \N$, this implies both $\lfloor \RePart Y_i + 1/2\rfloor = c_i$ and $\RePart Y_i > 1/2 \iff c_i > 0$.

To bound the dimensions (\Lean{SharedWidth.bound}, \Lean{WireCount.param\_count\_le}), use the head index set $\{*\}\sqcup (\{0,\dots,C-1\}\times\{0,1\}\times\{0,\dots,48L\})$, so $H = 2C(48L+1)+1 = 96CL + 2C + 1$ and $2H \le 195CL$.
The feature index type has cardinality $3C|J| + 288CL + 6C + 4 \le 300CL$ (since $|J| \le 2B \le 2L$, $C \ge 1$, $L \ge 2$), the inner width is $|J| + 3 \le 300CL$, and the output width is $3H = 288CL + 6C + 3 \le 300CL$.
Hence $m \le 300CL$ and
\[
  mpHD \;\le\; (300CL)(768L)(195CL) \;=\; 44{,}928{,}000\, C^2 L^3 \;\le\; 50{,}000{,}000\, C^2 L^3.
\]
For part~\textup{(3)}, the payload bound $|v_j|\le4R^2$ applies to both layers. A boundary mean lies in $[-4R^2,4R^2]$ before flooring. The fixed-grid masses lie in $[0,1]$, and the absolute sum of weighted ticks is at most $N(4R^2 S+1)\le R^{384}$. The ticks from $-R^{384}$ to $R^{384}$ give a common alphabet with $2R^{384}+1\le2^{384L+2}$ elements (\Lean{SharedCertificate.alphabet}).
\end{proof}

\filbreak
\begin{corollary}[Linear moduli with public positions]
\label{cor:conj19}
Let $\ell_N \coloneqq \max(2,\lceil\log_2(2N)\rceil)$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item For all integers $N \ge 3$, $1 \le C \le N$, and $N < M \le CN$, the cyclic $k=3$ specialization of Theorem~\ref{thm:main-upper} satisfies $L = 3\max(2,\lceil\log_2\max(M,N+3)\rceil) \le 6\ell_N$, resolves Boolean and exact-count $\mathrm{Match3}$ simultaneously at every row under both rounding modes, and obeys
  \[
    W(N,M,C) \;\le\; 10{,}800{,}000{,}000\, C^2 \ell_N^3 \;=\; O\!\left(C^2 \log^3 N\right).
  \]
  \item For every fixed integer $C \ge 2$ and every real $\delta > 0$, there exists $N_0(C,\delta)$ such that for every $N \ge N_0(C,\delta)$ and \emph{every} modulus $M$ with $N < M \le CN$, the same guarantees (\Lean{FiniteGroups.Good}) hold at cost
  \[
    W(N,M,C) \;<\; N^\delta.
  \]
\end{enumerate}
\end{corollary}

\begin{proof}
For part~\textup{(a)} (\Lean{LinearModuli.linear\_range}), when $3 \le N$, $C \le N$ and $M \le CN$, we have $\max(M,N+3) \le N^2 + 3 \le (2N)^2 \le 2^{2\ell_N}$, so $B \le 2\ell_N$ and $L = 3B \le 6\ell_N$ (\Lean{LinearModuli.precision}).
Substituting $L \le 6\ell_N$ into $5\times 10^7 C^2 L^3$ gives $5\times 10^7 \cdot 216\, C^2 \ell_N^3 = 1.08\times 10^{10} C^2 \ell_N^3$.
For~\textup{(b)}, since $\ell_N = O(\log N)$ while $C$ is fixed, $1.08\times 10^{10} C^2 \ell_N^3 = o(N^\delta)$ (\Lean{LinearModuli.subpower}, via \Lean{OrderBudget.subpower}).
\end{proof}

\subsection{Signed integer sizes in the construction}
\label{sec:registers}
Table~\ref{tab:registers} bounds temporary registers separately for Theorem~\ref{thm:main-upper}. We have $R\ge4$, $B\le L\le R$, $N,M,C,k\le R$ and $K+1\le R^5$. Precompute the rounded coefficients and take the exact normalized mean in boundary mode and the grid-rounded exponential in fixed mode as primitives.

Store $v$ as the signed tick $Sv$, using two ticks for a complex scalar. Products have denominator $S^2$. If input ticks are bounded by $X,Y$ per coordinate, each component of any partial sum of $n$ complex products is bounded by $2nXY$, even mid-product. Keep indices and the copy dot product as integers. Use signed floor division at each prescribed rounding.
For a fixed-grid head put $m_j=S e_j$, $V_j=S v_j$ and $D_*=\sum_j m_j$. Since some logit is zero, $S\le D_*\le RS$. Thus $w_j=\lfloor S m_j/D_*\rfloor$ lies in $[0,S]$. Each weighted tick is $\lfloor w_jV_j/S\rfloor$. For recovery write $U=S\hat u$ and $A=S\hat a\ge S/6$. Its output tick is $\lfloor bUS/A\rfloor$. In either mode each recovered complex moment has magnitude at most $4NR^2+R^{-170}\le R^6$ by Table~\ref{tab:moment-errors}.

\begin{table}[!htb]
\centering
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{3.05cm}>{\raggedright\arraybackslash}p{12.30cm}@{}}
\toprule
\textbf{Stage} & \textbf{Absolute integer bounds before division} \\
\midrule
Score products & The slope tick has magnitude $\le12LS+1$. All partial chart sums lie in $[0,BP]\subseteq[0,R^2]$, giving $13R^3S$ for the score tick. The absolute copy terms sum to at most $768LR^2\le768R^3$. \\
Normalization & $D_*\le RS$, $S m_j\le S^2$, and $|w_j V_j|\le4R^2S^2$. For the head output, any partial sum of weighted ticks is bounded by $R(4R^2S+1)\le R^{384}$. A boundary mean uses at most $4R^2S+1$ ticks by convexity. \\
Recovery & $|bUS|\le R\cdot R^{384}\cdot S=R^{577}$. Divide by $A$. \\
First transform & At most $R^5$ products of rounded coefficients and moments give $2R^5(R^{130}S)(R^6S)=2R^{141}S^2$. Divide by $S$. \\
Newton and powers & Each partial sum is bounded by $2R(RS)(2RS)=4R^3S^2$ since $|\hat P_t|\le N+1$. Divide by $aS$ for degree $a$ in Newton's recurrence, or by $S$ for a power step. \\
Second-layer blend & In~\eqref{eq:blend-value} the complex magnitude before scaling is $\le R^{132}$. Bound integer partial sums by $2R(R^{130}S)(RS)=2R^{132}S^2$. Divide by $S R^{132}$. \\
Readout & $D_0$ times the sum of moment ticks is bounded by $R^{132} R\,R^5(R^6 S)=R^{144}S$. Divide by $M$. Adding $S/2$ to the real output tick gives magnitude $\le2RS$ since $c_i\le N^d\le R$ and $|Y_i-c_i|<1/2$. \\
\bottomrule
\end{tabular}
\caption{Bounds on temporary integer registers. Each entry is at most $R^{577}=2^{577L}<2^{768L-1}$, leaving room for the sign in $768L$ bits.}
\label{tab:registers}
\end{table}


\section{One-Layer Lower Bounds and Uniform Depth Separations}
\label{sec:lower}

For exact softmax followed by monotone coordinatewise quantization we prove a linear lower bound on $Hmp$ at fixed order. For internal fixed-grid heads we bound $H(m+1)(p+\lceil\log_2 N\rceil+2)$ at $M=2N$ by counting the bits needed to transmit sums of ticks.

\subsection{Reducing one exact-softmax layer to a comparison tree}
For each target symbol $z\in\Z/M\Z$ at position $0$, a target-dependent family (\Lean{Anchored.Family}) supplies a single-layer attention network $A(z)$ with $H$ heads, $m$ visible coordinates per head, arbitrary real position- and symbol-dependent scores $s_{h,j}(x_j)$ and values $v_{h,o,j}(x_j)$ (which may depend arbitrarily on $z$), monotone nondecreasing coordinatewise quantizers $q_{h,o}: \R \to \R$ attaining at most $2^p$ distinct values on inputs with $x_0 = z$, and an arbitrary Boolean readout $\mathrm{out}_z: \R^{H\times m} \to \{0,1\}$.

Partition the non-target positions $\{1,\dots,N-1\}$ between Alice ($S \setminus \{0\}$) and Bob ($\{1,\dots,N-1\} \setminus S$), with the target $x_0 = z$ fixed and public.
For any head $h$ and output coordinate $o$, the numerator and denominator of the exact softmax mean split across the two parties, giving
\begin{equation}
\label{eq:ratio-split}
  y \;=\; \frac{A + B}{C + D}, \qquad C + D > 0,
\end{equation}
where Alice knows $(A, C)$ and Bob knows $(B, D)$ (including the fixed target contribution on Alice's side).
For any real threshold $\tau \in \R$, clearing the positive denominator $C + D$ gives the following single comparison of private real numbers
\begin{equation}
\label{eq:clear-denom}
  y \;\ge\; \tau \quad \Longleftrightarrow \quad A - \tau C \;\ge\; \tau D - B.
\end{equation}

\begin{lemma}[Comparison-tree simulation, \Lean{RatioProtocol.simulate}, \Lean{Anchored.reduction}]
\label{lem:ratio-sim}
Suppose a target-dependent single-layer family $A$ with $H$ heads, $m$ visible coordinates per head, and monotone coordinatewise quantizers taking at most $2^p$ values solves a split decision problem at fixed public target $x_0 = z$.
Then there exists a deterministic real-comparison tree of depth at most $Hmp$ deciding the same two-party problem.
\end{lemma}

\begin{proof}
Fix a coordinate $(h,o)$ and order the finitely many attained quantized outputs $y_1 < y_2 < \dots < y_r$ ($r \le 2^p$).
By monotonicity of $q_{h,o}$, for each rank threshold $u \in \{1,\dots,r\}$ the preimage $\{y : q_{h,o}(y) \ge y_u\}$ is an upper ray on the finite set of attainable means.
Taking $\tau_u$ to be the minimum attainable exact mean in this preimage (or an upper bound above all means if empty), we have $q_{h,o}(y) \ge y_u \iff y \ge \tau_u$ on all inputs, handling ties without continuity assumptions (\Lean{RankCode.code}).
Binary search determines the exact quantized output of coordinate $(h,o)$ in at most $p$ comparisons of the form~\eqref{eq:clear-denom}.
Repeating across all $Hm$ coordinates recovers the full input to $\mathrm{out}_z$ in depth at most $Hmp$.
\end{proof}

\begin{remark}[Boundary of Lemma~\ref{lem:ratio-sim}]
The readout $\mathrm{out}_z$ may combine all $Hm$ quantized coordinates arbitrarily.
However, if several exact unrounded softmax ratios are summed \emph{before} the first quantization, a threshold on their sum need not reduce to a single comparison of private reals.
Our boundary-rounded two-layer construction satisfies the coordinatewise condition because distinct heads write to disjoint channels.
\end{remark}

\subsection{A self-contained comparison-rectangle lower bound for set disjointness}
Let $\mathrm{Bits}_n = \{0,1\}^n$. Two strings $a, b \in \mathrm{Bits}_n$ \emph{meet} if there exists $j$ with $a_j = b_j = 1$. Otherwise they are \emph{disjoint}.
A deterministic real-comparison tree of depth $h$ queries tests of the form $f(a) \ge g(b)$ at internal nodes for arbitrary real functions $f, g: \mathrm{Bits}_n \to \R$, and outputs a Boolean at each leaf.
This is the real communication model studied, for instance, by Beame et al.~\cite[Theorem~20]{Stabbing}. The asymptotic $\Omega(n)$ bound follows from the rectangle method of Chattopadhyay, Lovett and Vinyals~\cite{CLV2019}. Their Lemma~4.9 treats equality queries. For comparisons, combine their Lemmas~3.5 and~3.7 at exponent $5/9$ with the same disjoint-entry density $(3/4)^n$ and maximum disjoint-rectangle fraction $2^{-n}$. The factor inside their logarithm is $[(3/4)2^{4/9}]^n$, which grows exponentially. We give a direct proof with an explicit constant for the reductions below.

\filbreak
\begin{theorem}[Comparison-tree lower bound for set disjointness, \Lean{GT.cap}, \Lean{GT.lower}]
\label{thm:gt-lower}
Let $\mathcal{T}$ be a deterministic real-comparison tree of depth $h$ that decides whether $a, b \in \mathrm{Bits}_n$ meet on a combinatorial rectangle $\mathcal{A} \times \mathcal{B} \subseteq \mathrm{Bits}_n \times \mathrm{Bits}_n$.
Writing $\alpha = |\mathcal{A}|$, $\beta = |\mathcal{B}|$, and $z = |\{(a,b) \in \mathcal{A}\times\mathcal{B} : a,b \text{ disjoint}\}|$, we have
\begin{equation}
\label{eq:rect-potential}
  z^9 \;\le\; 16^n\, (100^9)^h\, (\alpha \beta)^5.
\end{equation}
In particular, any depth-$h$ real-comparison tree deciding set intersection on all of $\mathrm{Bits}_n \times \mathrm{Bits}_n$ satisfies
\begin{equation}
\label{eq:gt-linear}
  n \;\le\; 256\, h.
\end{equation}
\end{theorem}

\begin{proof}
We prove~\eqref{eq:rect-potential} by outer induction on $h$ and inner strong induction on $\alpha = |\mathcal{A}|$.

\emph{Base cases.} If $\alpha\beta \le 2^n$, then $z \le \alpha\beta$ gives $z^9 \le (\alpha\beta)^4 (\alpha\beta)^5 \le 16^n (\alpha\beta)^5 \le 16^n (100^9)^h (\alpha\beta)^5$.
At a leaf ($h=0$), either the leaf outputs \textsc{True} (forcing $z = 0$) or it outputs \textsc{False}, meaning every pair $(a,b) \in \mathcal{A}\times\mathcal{B}$ is disjoint.
In the latter case no coordinate can be $1$ in both some $a\in\mathcal{A}$ and some $b\in\mathcal{B}$, so $(a,b) \mapsto a \vee b$ is injective on $\mathcal{A}\times\mathcal{B}$ and hence $\alpha\beta \le 2^n$ (\Lean{DisjointCounts.rectangle}), returning to the small-rectangle case.

\emph{Inductive step.} Suppose $h \ge 1$ and $\alpha\beta > 2^n$ (which forces $\alpha \ge 2$ since $\beta \le 2^n$).
Let $f(a) \ge g(b)$ be the root comparison of $\mathcal{T}$.
Order the rows $a\in\mathcal{A}$ by nondecreasing $f(a)$, keeping every occurrence of a repeated value and breaking ties arbitrarily. Let $\mathcal{A}_0$ consist of the first $\lfloor\alpha/2\rfloor$ rows and let $\mathcal{A}_1$ consist of the rest. With $w=\max_{a\in\mathcal{A}_0} f(a)$ we have $f\le w$ on $\mathcal{A}_0$ and $f\ge w$ on $\mathcal{A}_1$ (\Lean{MedianSplit.split}).
Since $\alpha \ge 2$, both fractions $u_r \coloneqq |\mathcal{A}_r|/\alpha$ satisfy $0 < u_r \le 2/3$ and $u_0 + u_1 = 1$.
Partition $\mathcal{B} = \mathcal{B}_0 \sqcup \mathcal{B}_1$ by $\mathcal{B}_0 = \{b \in \mathcal{B} : g(b) \le w\}$ and $\mathcal{B}_1 = \{b \in \mathcal{B} : g(b) > w\}$, with fractions $v_0 + v_1 = 1$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[
  cell/.style={rectangle, draw=ink!60, minimum width=4.8cm, minimum height=1.35cm, align=center, font=\small}
]
  \node[cell, fill=lightsea] (c00) at (0, 1.35) {\textbf{$\mathcal{A}_0 \times \mathcal{B}_0$}\\Same tree $\mathcal{T}$, $|\mathcal{A}_0| < \alpha$\\Mass $\le 0.49\, z(u_0 + v_0)$};
  \node[cell, fill=sand] (c01) at (4.8, 1.35) {\textbf{$\mathcal{A}_0 \times \mathcal{B}_1$}\\$f \le w < g$ (\textsc{False})\\Depth $h-1$, mass $< z/100$};
  \node[cell, fill=sand] (c10) at (0, 0) {\textbf{$\mathcal{A}_1 \times \mathcal{B}_0$}\\$f \ge w \ge g$ (\textsc{True})\\Depth $h-1$, mass $< z/100$};
  \node[cell, fill=lightsea] (c11) at (4.8, 0) {\textbf{$\mathcal{A}_1 \times \mathcal{B}_1$}\\Same tree $\mathcal{T}$, $|\mathcal{A}_1| < \alpha$\\Mass $\le 0.49\, z(u_1 + v_1)$};

  \node[font=\small\bfseries, above=0.12cm of c00] {Bob low ($g \le w$, frac.\ $v_0$)};
  \node[font=\small\bfseries, above=0.12cm of c01] {Bob high ($g > w$, frac.\ $v_1$)};
  \node[font=\small\bfseries, left=0.18cm of c00, align=right] {Alice low\\($f \le w$, frac.\ $u_0$)};
  \node[font=\small\bfseries, left=0.18cm of c10, align=right] {Alice high\\($f \ge w$, frac.\ $u_1$)};
\end{tikzpicture}
\caption{The $2\times 2$ median split in Theorem~\ref{thm:gt-lower}. The indicated bounds on disjoint pairs assume a violation of~\eqref{eq:rect-potential}. Off-diagonal quadrants resolve the comparison. Diagonal quadrants shrink $|\mathcal{A}|$.}
\label{fig:median-split}
\end{figure}

Assume for contradiction that $z^9 > 16^n (100^9)^h (\alpha\beta)^5$.
Write $z_{rs}$ for the number of disjoint pairs in $\mathcal{A}_r \times \mathcal{B}_s$, so $z = z_{00} + z_{01} + z_{10} + z_{11}$ (Figure~\ref{fig:median-split}).
\begin{itemize}[leftmargin=1.8em]
  \item On $\mathcal{A}_0 \times \mathcal{B}_1$, every pair has $f(a) \le w < g(b)$, so the \textsc{False} subtree of depth $h-1$ decides it. By induction on $h$,
  \[
    z_{01}^9 \;\le\; 16^n (100^9)^{h-1} (\alpha\beta)^5 \;<\; \left(\frac{z}{100}\right)^9 \implies z_{01} < \frac{z}{100}.
  \]
  Similarly, on $\mathcal{A}_1 \times \mathcal{B}_0$ we have $f(a) \ge w \ge g(b)$, so the \textsc{True} subtree gives $z_{10} < z/100$.
  \item On $\mathcal{A}_r \times \mathcal{B}_r$ ($r \in \{0,1\}$), if $v_r=0$ then $z_{rr}=0$. Otherwise $|\mathcal{A}_r| < \alpha$, so applying the inner induction hypothesis to the same tree $\mathcal{T}$ gives
  \[
    z_{rr}^9 \;\le\; 16^n (100^9)^h (u_r v_r \alpha\beta)^5 \;<\; (u_r v_r)^5 z^9
    \implies z_{rr} \;\le\; z (u_r v_r)^{5/9}.
  \]
  Because $u_r \le 2/3$ and $v_r \le 1$, we have $u_r v_r \le 2/3$, and $(2/3)^{1/18} < 0.98$ (indeed $(98/100)^{18} > 2/3$).
  Combined with AM--GM ($\sqrt{u_r v_r} \le (u_r + v_r)/2$), this yields
  \[
    z_{rr} \;\le\; z \sqrt{u_r v_r}\, (u_r v_r)^{1/18} \;\le\; 0.49\, z (u_r + v_r)
  \]
  (\Lean{Potential.combine}).
\end{itemize}
Summing all four quadrants and using $u_0 + u_1 + v_0 + v_1 = 2$ gives
\[
  z \;=\; z_{00} + z_{11} + z_{01} + z_{10} \;<\; 0.49\, z \cdot 2 + \frac{2z}{100} \;=\; z,
\]
a contradiction. This proves~\eqref{eq:rect-potential}.

Finally, at the root $\mathcal{A} = \mathcal{B} = \mathrm{Bits}_n$, we have $\alpha = \beta = 2^n$, and counting disjoint coordinate pairs gives $z = 3^n$ (\Lean{DisjointCounts.all\_count}).
Inequality~\eqref{eq:rect-potential} becomes $3^{9n} \le 16^n (100^9)^h 2^{10n}$, i.e.,
\[
  \left(\frac{19683}{16384}\right)^n \;\le\; 100^{9h}.
\]
Since $(19683/16384)^{256} > 100^9$ (verified in exact integer arithmetic in \Lean{Potential.root}), taking logarithms yields $n \le 256h$.
\end{proof}

\subsection{Encoding set disjointness into cyclic additive matching}
We now embed $\mathrm{Bits}_n \times \mathrm{Bits}_n$ into $(\Z/M\Z)^N$ for every $M > N$.

\begin{theorem}[Single-layer exact-softmax lower bounds, \Lean{IntervalLower.linear}]
\label{thm:one-layer-exact}
Let $M > N \ge 2$ and let $A$ be a target-dependent single-layer family over $\Z/M\Z$ with $H$ heads, $m$ visible coordinates per head, and monotone coordinatewise quantizers attaining at most $2^p$ values (see also \Lean{ExactMatch3.linear}).
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2em]
  \item \textup{(General order $k = d+1 \ge 3$, both reuse and distinct policies)} If $N \ge 8d(d+1)$ and $A$ solves either the reuse or distinct Boolean order-$k$ additive matching problem at position $0$, then
  \begin{equation}
  \label{eq:interval-lb}
    N \;\le\; 4096\, (k-1)\, Hmp.
  \end{equation}
  \item \textup{(Reuse $\mathrm{Match3}$ for all $N \ge 8$)} If $N \ge 8$ and a single visible layer $L$ (with target fixed at $x_0 = 1$) solves reuse Boolean $\mathrm{Match3}$ at position $0$, then
  \begin{equation}
  \label{eq:exact-match3-lb}
    N \;\le\; 1024\, Hmp.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
For~\textup{(a)}, choose $t \coloneqq \lfloor N/(4d(d+1))\rfloor \ge 2$, $w \coloneqq (d+1)t$, and $n \coloneqq w - 1 \ge 1$ as in \Lean{IntervalBudget.choose}.
Then $4dw = 4d(d+1)t \le N < M$, $2n + d - 1 = 2(d+1)t + d - 3 \le 4d(d+1)t \le N$, and $N \le 16dn$ (since $t \ge 2$ gives $n = (d+1)t - 1 \ge \frac{d+1}{2}t$ and $4d(d+1)(t+1) \le 8d(d+1)t \le 16dn$).

Give every row $j \in \{0,\dots,N-1\}$ the base residue $-6t \pmod M$.
Position $0$ is the target (increment $0$).
For each bit $r \in \{1,\dots,n\}$, reserve Alice's row $r$ (increment $2w + r$ if $a_r = 1$, else $0$) and Bob's row $n+r$ (increment $4w - r$ if $b_r = 1$, else $0$).
All remaining $N - 1 - 2n \ge d - 2$ spare rows receive increment $0$.

Consider any $d$ witness indices $j_1,\dots,j_d$ (with or without reuse).
The $d+1$ base terms (target plus $d$ witnesses) sum to $-(d+1)\cdot 6t = -6w \pmod M$.
Each witness increment lies in $\{0\} \cup (2w, 3w) \cup (3w, 4w)$, so the integer sum $\Sigma$ of the $d$ increments satisfies $0 \le \Sigma < 4dw < M$.
Therefore $x_0 + \sum_{u=1}^d x_{j_u} \equiv 0 \pmod M$ if and only if $\Sigma = 6w$ in $\Z$.
\begin{itemize}[leftmargin=1.8em]
  \item A single nonzero increment is strictly below $4w < 6w$.
  \item Three or more nonzero increments sum to strictly more than $3 \cdot 2w = 6w$.
  \item Two nonzero increments sum to $6w$ if and only if one comes from Alice's interval $(2w,3w)$ and one from Bob's interval $(3w,4w)$ with the \emph{same} bit index, since $(2w+r)+(4w-s)=6w+r-s$ (\Lean{IntervalTags.sound}).
\end{itemize}
Conversely, if $a_r = b_r = 1$, pairing Alice's row $r$, Bob's row $n+r$, and $d-2$ distinct spare rows forms a valid distinct-index witness (\Lean{IntervalTags.complete}).
Thus the reuse and distinct Boolean answers both coincide with $\mathrm{meets}(a,b)$.
By Lemma~\ref{lem:ratio-sim} and Theorem~\ref{thm:gt-lower}, $n \le 256 Hmp$, and $N \le 16dn$ yields~\eqref{eq:interval-lb}.

For~\textup{(b)}, set $n \coloneqq \lfloor (N-3)/2 \rfloor \ge 2$ (\Lean{ExactMatch3.lower}).
Set $x_0=1$ and use $1$ for every inactive bit and spare position. For $1\le r\le n$, give Alice's row $r$ the value $r+1$ if $a_r=1$ and Bob's row $n+r$ the value $M-2-r$ if $b_r=1$.
Every tag is in $[1,M-3]$, so $1+x_j+x_\ell$ is positive and less than $2M$. A match therefore requires $x_j+x_\ell=M-1$. A filler cannot contribute since it would need $M-2$. Two low tags sum to at most $2(n+1)\le N-1<M-1$. Two high tags sum to at least $2(M-2-n)\ge M$. A low and a high sum to $M-1$ precisely for equal bit indices (\Lean{AllEncoding.correct}).
Applying Lemma~\ref{lem:ratio-sim} and Theorem~\ref{thm:gt-lower} gives $\lfloor(N-3)/2\rfloor \le 256 Hmp$, hence $N \le 1024 Hmp$ for $N \ge 8$.
\end{proof}

\subsection{Single-layer lower bound for internal fixed-grid heads}
For the internal fixed-grid primitive (\Lean{FullHead.head}), where the output is not a monotone function of the exact ratio, we use a direct two-round integer-sum communication bound (\Lean{OneLayer.lower}).

\begin{theorem}[Fixed-grid single-layer lower bound, \Lean{OneLayer.lower}]
\label{thm:one-layer-grid}
Let $N \ge 3$ and $M = 2N$. Suppose a single internal fixed-grid attention layer with $H$ heads, $m$ visible coordinates per head, arbitrary position- and symbol-dependent scores and values at fixed target $x_0 = 1$, and an arbitrary Boolean decoder solves reuse $\mathrm{Match3}$ at row $0$ on all inputs with $x_0 = 1$.
If every individual integer exponential mass $S e_j$ and every individual weighted summand tick $S\qop(\qop(e_j/Z)v_j)$ has absolute value at most $2^p$ on all such inputs, then
\begin{equation}
\label{eq:fixed-grid-lb}
  \left\lfloor\frac{N-1}{2}\right\rfloor \;\le\; 2 H (m+1)\bigl(p + \lceil \log_2 N \rceil + 2\bigr).
\end{equation}
\end{theorem}

\begin{proof}
Set $n = \lfloor (N-1)/2 \rfloor \ge 1$.
Use the target-$1$ split encoding on $2n$ non-target positions. Alice holds rows $1,\dots,n$ with labels $r+1$ or $1$, and Bob holds rows $n+1,\dots,2n$ with labels $2N-2-r$ or $1$. Any spare row has label $1$. A witness pair must sum to $2N-1$. A filler would need the absent label $2N-2$, two low labels sum to at most $2(n+1)\le N+1<2N-1$, and two high labels sum to at least $2(2N-2-n)\ge2N$. A low and a high work exactly when they encode the same bit (\Lean{Encoding.correct}).

Assign the target and any spare row to Alice. Each party first transmits its partial sum of integer exponential masses for all $H$ heads.
Each partial sum lies in $[-N 2^p, N 2^p]$ and hence fits in $p + \lceil \log_2 N \rceil + 2$ bits.
Once both parties add their partial masses to obtain the exact global denominator $Z_h$ for every head $h$, each party locally computes its own weighted summand ticks and transmits its partial sums across all $Hm$ output coordinates, costing another $Hm(p + \lceil\log_2 N\rceil + 2)$ bits per party.
The entire two-round transcript has at most $2H(m+1)(p + \lceil\log_2 N\rceil + 2)$ bits and determines all $Hm$ head outputs—hence the set-intersection answer—exactly.
If two distinct strings $a \neq a' \in \mathrm{Bits}_n$ produced the same transcript on $(a,\bar{a})$ and $(a',\bar{a}')$ (where $\bar{a}$ is the bitwise complement of $a$), the rectangle property of two-round deterministic protocols would assign the same transcript to the crossed inputs $(a,\bar{a}')$ and $(a',\bar{a})$, at least one of which intersects (\Lean{Transcript.bound}).
Thus the $2^n$ complementary pairs require $2^n$ distinct transcripts, giving~\eqref{eq:fixed-grid-lb}.
\end{proof}

\subsection{Uniform depth separations}
The first separation uses Theorems~\ref{thm:main-upper} and~\ref{thm:one-layer-exact}. The second uses a smaller cyclic construction and Theorem~\ref{thm:one-layer-grid}.

\begin{corollary}[Uniform exact-softmax depth separation, \Lean{AnchoredGap.separation}]
\label{cor:gap-exact}
Let $\ell_N = \max(2,\lceil\log_2(2N)\rceil)$ and define the two-layer resource envelope (see also \Lean{BothGap.separation})
\[
  E(N,d) \;\coloneqq\; 2 \times 10^8\,\bigl((d+1)\max(2,\lceil\log_2\max(2N,N+3)\rceil)\bigr)^3.
\]
For sufficiently large $N$, both statements hold simultaneously for all $N<M\le2N$ and all $k=d+1$ with $3\le k\le\ell_N$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item The two-layer cyclic network of Theorem~\ref{thm:main-upper} ($C=2$) solves both reuse and distinct order-$k$ exact counting and decision under both rounding modes with resource product $W_2 \le E(N,d) = O(k^3 \log^3 N) = O(\log^6 N)$.
  \item Every target-dependent exact-softmax single-layer family with monotone coordinatewise $\le 2^p$-value quantization solving either reuse or distinct order-$k$ matching obeys $N \le 4096(k-1)Hmp$ and has cost $Hmp>E(N,d)$.
\end{enumerate}
In particular, across $N < M \le 2N$, two layers cost $O(\log^3 N)$ vs.\ $\Omega(N)$ at fixed $k$, and $O(\log^6 N)$ vs.\ $\Omega(N/\log N)$ up to $k = \lceil\log_2(2N)\rceil$.
\end{corollary}

\begin{proof}
For $N\ge3$ we have $\max(2N,N+3)=2N$. Thus $E=2\times 10^8 k^3\ell_N^3\le 2\times 10^8\ell_N^6$. Eventually $N\ge 8\ell_N^2$ and $N>4096\ell_N E$ uniformly in the given range, since $\ell_N^7=o(N)$. Apply the two theorems with $C=2$ and $k-1\le\ell_N$.
\end{proof}

\filbreak
\begin{corollary}[Explicit fixed-grid separation at $M=2N$, \Lean{Separation.one\_layer\_fails}]
\label{cor:gap-grid}
Fix $N\ge2^{48}$ and $M=2N$. For reuse $\mathrm{Match3}$ we have the following separation (upper bound in \Lean{Separation.upper}).
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item The two-layer fixed-grid construction uses $m \le 600\ell_N$, $H = 192\ell_N + 5$, $p = 768\ell_N$, $D = 2$, with $W_2 \le 2\times 10^8 \ell_N^3$.
  \item Every internal fixed-grid single-layer solver with $m \le 600\ell_N$, $H \le 192\ell_N + 5$, and tick bound $p \le 768\ell_N$ fails on some input with $x_0 = 1$.
\end{enumerate}
\end{corollary}

\begin{proof}
Write $L=\ell_N$ and $R=2^L\ge 2N$. For reuse triples each frequency needs only the first character sum $F_r=\sum_j\chi_r(x_j)$. Use two slots per row and the cyclic transform of Theorem~\ref{thm:spectral-transfer} below with unit payloads. Then $|\hat F_r-F_r|\le 2R^{-24}+NR^{-10}\le R^{-8}$. Form $\qop(\hat F_r^2)$ locally. Its distance from $F_r^2$ is at most $(2R+1)R^{-8}+\sqrt{2}R^{-192}\le 3R^{-7}$, so its magnitude is at most $4R^2$. The return transform at $x_i$ estimates the ordered count with error at most $R^{-5}+3R^{-7}<1/2$ by orthogonality. The construction uses $L=\ell_N$ in both passes (\Lean{FixedMatch.count\_error}, \Lean{Transformer.apply\_eq}). The dimensions follow from \Lean{Separation.upper}.

For the converse, $L\ge49$ implies $2^{31}L^3<2^L$ by induction from $49$, since $(L+1)^3<2L^3$. As $2^L<4N$, we have $2^{29}L^3<N$. Under the stated caps the right side of~\eqref{eq:fixed-grid-lb} is at most $2\cdot195\cdot601\cdot770 L^3<2^{28}L^3\le\lfloor(N-1)/2\rfloor$, a contradiction (\Lean{Separation.too\_small}).
\end{proof}

\section{Reusable Fourier Layer, Spectral Transfer, and Rank Barrier}
\label{sec:spectral}

The attention mechanism of Section~\ref{sec:two-layer} decouples cleanly from additive matching and implements a general dense discrete Fourier transform over $\Z/M\Z$ in one layer, and stable pointwise spectral filters in two layers. The following error bounds take the supplied payloads as given. Our finite-word constructions use grid payloads and require no exact encoding of arbitrary complex numbers.

\begin{theorem}[Fourier sums and spectral transfer, \Lean{FourierLayer.matrix}, \Lean{Spectral.transfer}]
\label{thm:spectral-transfer}
Let $N \ge 2$, $M \ge 1$, $L \ge 2$ with $N, M \le R = 2^L$, and let $C \ge 1$ satisfy $M \le CN$ and $C \le M$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item \textbf{One-layer dense Fourier sum.} Given arbitrary cyclic keys $b_0,\dots,b_{N-1} \in \Z/M\Z$ (repetitions allowed), complex payloads $v_0,\dots,v_{N-1} \in \C$ with $|v_j| \le V \le 4R^2$, and per-slot query addresses $a_i \in \Z/M\Z$, a single attention layer (under either rounding mode) approximates $\sum_{j=0}^{N-1} \exp(2\pi\ii\, a_i b_j / M) v_j$ to within
  \[
    2 R^{-24} + N V R^{-10}.
  \]
  \item \textbf{Two-pass spectral transfer.} Use the keys and payloads of part~\textup{(1)} with $|v_j|\le4R^2$ and a return address $a_i\in\Z/M\Z$ at each row. Let $\phi: \Z/M\Z \times \C \to \C$ be any row-local spectral map applied to the Pass-1 outputs $\hat{F}_r$ at each frequency $r \in \Z/M\Z$, and let $B: \Z/M\Z \to \C$ be ideal target spectral values. If $|\phi(r,\hat{F}_r)| \le 4R^2$ and $|\phi(r,\hat{F}_r) - B_r| \le \delta$ for all $r$, then Pass~2 approximates the positive-sign Fourier sum $\frac{1}{M}\sum_{r=0}^{M-1} \exp(2\pi\ii\, r a_i / M) B_r$ at every target $a_i$ to within
  \[
    R^{-5} + \delta.
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
For the first assertion take the cyclic bit chart with $B=L$ and a single power. The integer phase is the sum of the query bits times the residues $2^t b_j\bmod M$ for $0\le t<L$. Apply Lemma~\ref{lem:phase-approx}\textup{(a)} to the unrounded coefficients. The kernel error contributes at most $NV R^{-10}$. Each exact exponential moment has magnitude at most $4R^3$. The final floor, moment errors from Table~\ref{tab:moment-errors} and coefficient floors contribute, in that order,
\[
  R^{-190}+(K+1)R^{130}R^{-170}+(K+1)R^{-190}\,4R^3
  \;\le\; R^{-190}+R^{-35}+4R^{-182}\;\le\;2R^{-24}
\]
in either mode (\Lean{FourierLayer.error}).

For the second assertion, the first layer queries the packed frequencies and copies $(i,a_i)$ to the middle map. It can therefore use $\widetilde B_r=\phi(r,\hat F_r)$ as its payload and $a_i$ as its return query (\Lean{Spectral.middle\_eq}). In the return layer, each of the $C$ slots contributes at most $2R^{-24}$ of arithmetic error before division by $M$. Together with the last floor this costs at most $2R^{-23}$ since $C\le M$. There are exactly $M$ active frequencies, each with payload of magnitude at most $4R^2$, so their averaged kernel error is at most $4R^{-8}$. The sum is at most $R^{-5}$ for $R\ge4$. Finally, replacing $\widetilde B$ by $B$ changes the average by at most $\delta$ because every character has unit magnitude.
\end{proof}

With positive exponents in the forward transform, the displayed return sum evaluates the inverse at $-a_i$. For example, two parallel transforms followed by pointwise multiplication and a negated return query approximate circular convolution. This application requires a bound on the product error and a check of the payload cutoff. The next proposition explains why compressing the entire zero-sum kernel into a short separable expansion would face a rank obstruction.

\begin{proposition}[Vocabulary-wide kernel rank barrier, \Lean{KernelRank.lower}, \Lean{KernelRank.exact}]
\label{prop:kernel-rank}
Fix $M \ge 1$ and $x \in \Z/M\Z$. If functions $f_1,\dots,f_s, g_1,\dots,g_s: \Z/M\Z \to \C$ satisfy
\[
  \left|\sum_{t=1}^{s} f_t(a)\, g_t(b) - \ind[x + a + b = 0]\right| \;<\; \frac{1}{M}
  \qquad \text{for all } a, b \in \Z/M\Z,
\]
then $s \ge M$.
\end{proposition}

\begin{proof}
Define matrices $F \in \C^{M \times s}$ by $F_{a,t} = f_t(a)$ and $G \in \C^{s \times M}$ by $G_{t,j} = g_t(-x-j)$.
Since $x + a + (-x - j) = 0 \iff a = j$, the product $A \coloneqq FG \in \C^{M\times M}$ satisfies $|A_{a,j} - \delta_{a,j}| < 1/M$ for all $a,j$.
Suppose $A v = 0$ for some nonzero $v \in \C^M$, and choose $i$ maximizing $|v_i| > 0$.
Then $v_i = ((I - A)v)_i = \sum_j (\delta_{i,j} - A_{i,j})v_j$, giving the contradiction
\[
  |v_i| \;\le\; \sum_{j} |\delta_{i,j} - A_{i,j}|\,|v_j| \;<\; \sum_{j} \frac{1}{M}|v_i| \;=\; |v_i|.
\]
Hence $A = FG$ is injective, which implies $G: \C^M \to \C^s$ is injective and therefore $s \ge M$.
\end{proof}

\begin{remark}[Scope of Proposition~\ref{prop:kernel-rank}]
Proposition~\ref{prop:kernel-rank} obstructs shrinking the fixed Fourier expansion across the entire vocabulary $\Z/M\Z \times \Z/M\Z$ independently of the input.
Adaptive networks can use the $N$ observed rows. For example, at $M=N^4$ a separate construction in~\cite{Match3Repo} decides the triple problem with five position-free layers and $W=O(\sqrt{N}\log N)$ (\Lean{FiveMatrix.quartic}, \Lean{FiveMatrix.resource}).
\end{remark}

\section{Formal Verification, Numerical Checks, and Provenance}
\label{sec:verification}

\subsection{Machine-checked Lean~4.24.0 verification}
The companion repository~\cite{Match3Repo} contains the main upper bounds, lower bounds and separations in Lean~4.24.0 with Mathlib~v4.24.0. The declarations specify the verified models. The prose derivations, examples, interpretation of Conjecture~19 and local register audit are separate from those declarations.
The formalization has two distributions.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2em]
  \item The modular build in \texttt{work/} (349 modules) covers this paper and four companion volumes. The linear-modulus extension is in \texttt{sprint/LinearModuli.lean}.
  \item Two files in \texttt{work/standalone/} import only Mathlib. They are \texttt{AdditiveMatching.lean} (32,432 lines) and \texttt{LinearModuli.lean} (7,923 lines).
\end{enumerate}
Table~\ref{tab:lean-audit} lists the principal definitions and theorems by section.
The modular and single-file logs in \nolinkurl{foundations/additive-matching-i-v/verification/} each report the same $972$ axiom checks across the five volumes. Of these, $969$ use a subset of \Lean{propext}, \Lean{Classical.choice} and \Lean{Quot.sound}, and $3$ use no axioms.
In \nolinkurl{work/standalone/LinearModuli.txt}, all $3$ declarations (\Lean{FiniteGroups.cyclic}, \Lean{LinearModuli.linear\_range}, and \Lean{LinearModuli.subpower}) report exactly \Lean{propext}, \Lean{Classical.choice}, and \Lean{Quot.sound}.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.04}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{9.9cm}@{}}
\toprule
\textbf{Paper section / result} & \textbf{Verified Lean~4.24.0 declarations} \\
\midrule
Problem definitions (\S\ref{sec:intro}) & \Lean{SharedRepeat.tuples}, \Lean{DistinctIdentity.count}, \Lean{TripleEquiv.\{ordered,distinct\}} \\
Attention semantics (\S\ref{sec:model}) & \Lean{GenericHead.head}, \Lean{RealHead.head}, \Lean{FullHead.head}, \Lean{SharedMatrix.layer} \\
Algebra \& Newton (\S\ref{sec:algebra}) & \Lean{SharedRepeat.tuple\_identity}, \Lean{Elementary.\{remove,double\}}, \Lean{Newton.\{identity,weighted\_exclude\}}, \Lean{DistinctIdentity.exclusion}, \Lean{Packing.sum\_zmod\_packed} \\
Character charts (\S\ref{sec:charts}) & \Lean{CyclicChart.chart}, \Lean{Walsh.system}, \Lean{ShortBasis.exists\_basis}, \Lean{CharacterRoot.represent}, \Lean{CharacterChart.abelian} \\
Exp.\ bank \& softmax (\S\ref{sec:exp-basis}) & \Lean{PhaseBounds.poly\_expansion}, \Lean{PhaseApprox.approximation}, \Lean{SharedPhase.\{weights,error,grid\_error\}}, \Lean{SoftmaxSums.split\_softmax\_recovery}, \Lean{SharedRows.copy\_eq}, \Lean{Balanced.halves} \\
Error \& Theorem~\ref{thm:main-upper} (\S\ref{sec:two-layer}) & \Lean{Coord.bound}, \Lean{RealCoord.coord\_err}, \Lean{SharedBank.\{sample\_error,analyze\}}, \Lean{NewtonError.propagate}, \Lean{Blend.\{value,row\_error\}}, \Lean{SharedCorrect.recover}, \Lean{SharedWidth.bound}, \Lean{SharedCertificate.\{budget,alphabet\}}, \Lean{FiniteGroups.\{two\_layers,cyclic,xor,abelian\}} \\
Corollary~\ref{cor:conj19} (\S\ref{sec:two-layer}) & \Lean{LinearModuli.\{precision,linear\_range,subpower\}}, \Lean{Certificate.\{two\_layers,subpower\}} \\
Lower bounds (\S\ref{sec:lower}) & \Lean{Anchored.\{Family,bits,reduction\}}, \Lean{RankCode.code}, \Lean{RatioProtocol.simulate}, \Lean{DisjointCounts.\{all\_count,rectangle\}}, \Lean{MedianSplit.split}, \Lean{Potential.\{combine,root\}}, \Lean{GT.\{cap,lower\}}, \Lean{IntervalTags.\{sound,complete\}}, \Lean{IntervalLower.linear}, \Lean{ExactMatch3.linear}, \Lean{OneLayer.lower} \\
Separations (\S\ref{sec:lower}) & \Lean{AnchoredGap.separation}, \Lean{BothGap.separation}, \Lean{Separation.\{upper,one\_layer\_fails\}} \\
Spectral \& rank (\S\ref{sec:spectral}) & \Lean{FourierLayer.matrix}, \Lean{Spectral.\{synthesis,transfer\}}, \Lean{KernelRank.\{lower,exact\}} \\
\bottomrule
\end{tabular}
\caption{Lean~4.24.0 entry points for the statements and their proofs.}
\label{tab:lean-audit}
\end{table}

\subsection{Independent numerical cross-checks}
Two independent scripts in \texttt{work/} test the numerical formulas.
\begin{itemize}[leftmargin=1.8em]
  \item \textbf{Fixed-grid simulation.} The script \texttt{check\_shared.py} uses Arb ball arithmetic to execute the two-layer shared-moment fixed-grid algorithm for distinct subsets with certified floors on $6$ targeted cases ($21$ row outputs across $\Z/5\Z$, $\Z/6\Z$, $\Z/2\Z\times\Z/3\Z$, $(\Z/2\Z)^3$, and $(\Z/2\Z)^2$, including duplicates and $k > N$). All $21$ counts and Boolean outputs match exactly, with maximum observed sum of absolute real and imaginary errors $5.96 \times 10^{-106}$ (at $L=6$, $S=2^{1152}$).
  \item \textbf{Newton identities.} The double-precision script \texttt{check\_distinct.py} tests $7{,}523$ multisets ($6{,}120$ with duplicates, $589{,}423$ total identity evaluations across cyclic, XOR, and product groups). The largest absolute residual is $2.31 \times 10^{-14}$. The value-deletion tests confirm Example~\ref{ex:z5-dup}.
\end{itemize}
The numerical checks cover selected implementations and edge cases. The universal bounds are proved relative to the formal models.

\filbreak
\subsection{Limitations and open questions}
Can a constant number of position-free layers solve $\mathrm{Match3}$ at $M=N+1$ with $W=N^{o(1)}$? At the quartic modulus $M=N^4$, can one prove $W\ge N^c$ for some $c>0$ for every deterministic two-layer position-free transformer in either model of Section~\ref{sec:model}? A separate result on uniform replication (\Lean{AlphabetTransfer.equivalence} in~\cite{Match3Repo}) relates eventual subpolynomial feasibility at $M=N+1$ and $M=N^4$ for position-free exact means followed by zero-preserving output quantization. That reduction changes the sequence length polynomially. The vocabulary-wide rank obstruction does not control the adaptive information a second layer can receive.

\filbreak
\subsection{AI assistance and provenance disclosure}
Large language models assisted extensively with proof exploration, writing and revising Lean~4 proofs, generating numerical tests, drafting the manuscript and typesetting it.
OpenAI Codex conducted the mathematical review for this revision. It compared the manuscript with the formal definitions and cited literature, replayed the Lean proofs, tested finite examples and edited the text. This review was entirely automated.

\end{document}